\documentclass[pdflatex,sn-mathphys-num]{sn-jnl}

\usepackage{amsmath,amssymb,amsfonts,amsthm,mathtools}
\usepackage[title]{appendix}
\usepackage{booktabs}

\numberwithin{equation}{section}

\theoremstyle{thmstyleone}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{thmstyletwo}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\TT}{\mathbb{T}}
\newcommand{\TR}{\mathbb{T}_{\mathbb{R}}}
\newcommand{\VV}{\mathbb{V}}
\newcommand{\Sy}{\mathfrak{S}_4}
\newcommand{\sfB}{\mathsf{B}}
\newcommand{\sfM}{\mathsf{M}}
\newcommand{\bfE}{\mathbf{E}}
\newcommand{\Lop}{\mathcal{L}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\PD}{PD}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Sing}{Sing}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\im}{Im}

\begin{document}

\title[Guillera's formula for $56\sqrt7/\pi^2$]{Proof of a conjectural formula of Guillera for \texorpdfstring{$1/\pi^2$}{1/pi\textasciicircum 2}}

\author[1]{\fnm{Yaoran} \sur{Yang}}\email{yangyaoran@stu.scu.edu.cn}

\author*[1]{\fnm{Yutong} \sur{Zhang}}\email{yutongzhang@stu.scu.edu.cn}

\affil*[1]{\orgdiv{School of Mathematics}, \orgname{Sichuan University}, \orgaddress{\street{24 First Loop Road South Section I}, \city{Chengdu}, \postcode{610064}, \state{Sichuan}, \country{China}}}

\abstract{We prove the identity
\[
\sum_{n=0}^{\infty}\frac{(\frac12)_n(\frac18)_n(\frac38)_n(\frac58)_n(\frac78)_n}{n!^5}\,\frac{1920n^2+304n+15}{7^{4n}}=\frac{56\sqrt7}{\pi^2},
\]
which Guillera discovered experimentally in 2003. Up to a constant factor, the generating function of the coefficients is a period of a one-parameter family of fourfolds, namely double covers of $\mathbb{C}\times(\mathbb{C}^*)^3$. For the parameter value corresponding to $7^{-4}$ we construct an algebraic surface on the fourfold. It is swept out by lifts of rational curves totally tangent to the branch divisor and is birational to the product of an elliptic curve and the projective line. Using the inhomogeneous Picard--Fuchs equation of the associated normal function, we show that on a suitable isotypic component of the cohomology the class of the $4$-form whose period is a constant multiple of the sum of the series equals $56\sqrt{-7}\,(2\pi\mathrm{i})^2$ times the class of the surface. The formula follows by computing the intersection number of the surface with the cycle over which the period is taken. One step, the evaluation of a residue sum in the function field of the elliptic curve, is done by computer in exact arithmetic.}



\maketitle

\section{Introduction}\label{sec:intro}

For a complex number $a$ and an integer $n\ge 0$ let $(a)_n=a(a+1)\cdots(a+n-1)$ denote the Pochhammer symbol. In 1914 Ramanujan \cite{Ramanujan1914} recorded seventeen series for $1/\pi$ of the form $\sum_{n}c_n\,(\alpha+\beta n)\,z_0^n$, in which $c_n$ is a product of three Pochhammer symbols divided by $n!^3$ and $z_0$ is algebraic; see \cite{Zudilin2008} for a survey of their proofs and of the many generalisations found since. Guillera discovered analogous series for $1/\pi^2$, in which five Pochhammer symbols occur and the linear polynomial is replaced by a quadratic one. He proved several of them by the Wilf--Zeilberger method \cite{Guillera2002}, for instance
\[
\sum_{n=0}^{\infty}(-1)^n\frac{(\frac12)_n^5}{n!^5}\,\frac{820n^2+180n+13}{2^{10n}}=\frac{128}{\pi^2}.
\]
Further proofs, generalisations and interpretations can be found in \cite{Guillera2006,Zudilin2007,AlmkvistGuillera2012,Au2025}.

In 2003 Guillera found the following identity by an integer relation search \cite[(2-5)]{Guillera2003}.

\begin{theorem}\label{thm:main}
\[
\sum_{n=0}^{\infty}\frac{(\frac12)_n(\frac18)_n(\frac38)_n(\frac58)_n(\frac78)_n}{n!^5}\,\frac{1920n^2+304n+15}{7^{4n}}=\frac{56\sqrt7}{\pi^2}.
\]
\end{theorem}

The identity has so far been conjectural. It is entry~\#15 of the list of Guillera's formulas for $1/\pi^2$ in \cite[Table~2.10]{DPVZ2022} and appears there again as the conjectural identity \cite[(6.3)]{DPVZ2022}. The same paper conjectures that the underlying hypergeometric motive is related to the Asai $L$-function of a Hilbert modular form \cite[Conjecture~5.1]{DPVZ2022}. Au observes that it does not succumb to the method of Wilf--Zeilberger seeds, which has settled many other conjectures of this type \cite[\S3.4]{Au2025}. In this paper we prove Theorem~\ref{thm:main}. In our proof the value $56\sqrt7/\pi^2$ arises because a certain period equals $(2\pi\ii)^2$ times an algebraic number times the intersection number of an algebraic surface with the cycle of integration.

Algebraic cycles and normal functions have appeared before in the study of hypergeometric identities. For example, Kerr \cite{Kerr2026} uses hypergeometric normal functions to explain ``upside-down'' Ramanujan-type identities for $\zeta(3)$ and $\zeta(5)$ due to Guillera and to Au.

\subsection{Outline of the proof}\label{subsec:outline}

Write
\[
a_n=\frac{(\frac12)_n(\frac18)_n(\frac38)_n(\frac58)_n(\frac78)_n}{n!^5},\qquad F(z)=\sum_{n\ge0}a_nz^n,\qquad P(n)=1920n^2+304n+15,
\]
and $\theta=z\,\dd/\dd z$. The left-hand side of Theorem~\ref{thm:main} is $(P(\theta)F)(7^{-4})$. The proof has four steps.

\emph{Step 1: a period.} For $t\in\C$ let $X_t$ be the fourfold $Y^2=(1-u^4)\bigl(1-tu(x_1+x_2+x_3+x_4)\bigr)$, $x_1x_2x_3x_4=1$, with the $4$-form $\Omega_t=u\,\dd u\wedge\omega_0/Y$, where $\omega_0=\dd x_1\wedge\dd x_2\wedge\dd x_3/(x_1x_2x_3)$. For $|t|<1/4$ there is a compact $4$-cycle $\gamma$ on $X_t$ with $\int_\gamma\Omega_t=\pi(2\pi\ii)^3F(256t^4)$ (Lemma~\ref{lem:gamma}). Since $256t_0^4=7^{-4}$ for $t_0=1/28$, the series in Theorem~\ref{thm:main} equals $(\pi(2\pi\ii)^3)^{-1}\int_\gamma P(\theta)\Omega_{t_0}$, where $\theta=\frac t4\partial_t$ corresponds to $z\,\dd/\dd z$ under $z=256t^4$.

\emph{Step 2: an algebraic surface.} The fourfold $X_t$ is fibred over the $u$-line. Its fibres are double covers of the torus $\{x_1x_2x_3x_4=1\}$, branched along the surfaces $x_1+x_2+x_3+x_4=1/(tu)$. We construct rational curves in the torus that are totally tangent to these branch surfaces, one for each point of the elliptic curve $E\colon h^2=L(2L^2-3L+2)$. The preimage of each curve in the double cover splits into two components, and one of them sweeps out an algebraic surface $S\subset X_{t_0}$ (Section~\ref{sec:surface}). The construction rests on an identity between binary octic forms (Lemma~\ref{lem:key}). Geometrically, it says that certain plane sections of an octic threefold split into two quartic curves (Remark~\ref{rem:plane-sections}).

\emph{Step 3: the class of $S$.} The difference of the two components defines a normal function over the $u$-line. By a theorem of Griffiths \cite{Griffiths1979}, the normal function satisfies an inhomogeneous Picard--Fuchs equation (see also \cite{delAngelMullerStach2008,MorrisonWalcher2009,LiLianYau2012}). In our situation the inhomogeneous term can be computed from local data at the points of tangency. We carry this out in Section~\ref{sec:normal-function} and translate the result into cohomology in Section~\ref{sec:class}. On a suitable isotypic component this gives $(2\pi\ii)^2\,\PD(S)=[P(\theta)\Omega_{t_0}]/(56\sqrt{-7})$; see Theorem~\ref{thm:class} for the precise statement.

\emph{Step 4: an intersection number.} The surface $S$ meets $\gamma$ transversally in exactly two points, both with local intersection number $+1$ (Proposition~\ref{prop:intersection}). Pairing the identity of Step~3 with $\gamma$ gives $\int_\gamma P(\theta)\Omega_{t_0}=2\cdot56\sqrt{-7}\,(2\pi\ii)^2$, which by Step~1 implies Theorem~\ref{thm:main} (Section~\ref{sec:proof}).

The evaluation of the residue sum in Proposition~\ref{prop:source} is a finite but lengthy computation in the function field of $E$. We carried it out in exact arithmetic with SymPy and checked it by numerical contour integration (Appendix~\ref{app:computation}). All other computations in the paper can be checked by hand.

\subsection{Conventions}\label{subsec:conventions}

Complex manifolds, their complex submanifolds and algebraic cycles carry their canonical orientations. Let $A$ and $B$ be oriented submanifolds, or piecewise smooth chains, of complementary dimensions in an oriented manifold, meeting transversally at a point $p$. The local intersection number at $p$ is $+1$ if an oriented basis of $T_pA$ followed by an oriented basis of $T_pB$ is an oriented basis of the ambient tangent space, and $-1$ otherwise; if $A$ and $B$ meet transversally in finitely many points, $A\cdot B$ is the sum of the local intersection numbers. For a closed, not necessarily compact, oriented cycle $Z$ of real codimension $k$ we write $\PD(Z)$ for its Poincar\'e dual in $H^k(-,\Q)$, normalised by $\int_c\PD(Z)=Z\cdot c$ for every compact $k$-cycle $c$ meeting $Z$ transversally; equivalently $\int\alpha\wedge\PD(Z)=\int_Z\alpha$ for closed compactly supported forms $\alpha$ \cite{BottTu1982}. Cohomology with complex coefficients is identified with de Rham cohomology. Finally, $\sqrt{-7}:=\ii\sqrt7$.

\section{The fourfold and the period}\label{sec:fourfold}

\subsection{The fourfold}\label{subsec:fourfold}

Let $\TT=\{x\in(\C^*)^4 : x_1x_2x_3x_4=1\}$; we use $x_1,x_2,x_3$ as coordinates and $x_4=(x_1x_2x_3)^{-1}$. Put $\Phi(x)=x_1+x_2+x_3+x_4$ and $\omega_0=\dd x_1\wedge\dd x_2\wedge\dd x_3/(x_1x_2x_3)$, and let $\TR=\{|x_1|=|x_2|=|x_3|=1\}$, oriented by $\dd\arg x_1\wedge\dd\arg x_2\wedge\dd\arg x_3$, so that $\int_{\TR}\omega_0=(2\pi\ii)^3$.

For $t\in\C$ let $X_t\subset\C\times\TT\times\C$ be the fourfold defined by $Y^2=f$, where $f=(1-u^4)\bigl(1-tu\Phi(x)\bigr)$, and let $\mathrm{pr}\colon X_t\to\C$ be the projection $(u,x,Y)\mapsto u$. The singular points of $X_t$ are the points with $Y=0$ and $\dd f=0$. Where $u^4=1\ne tu\Phi$ we have $\partial_uf=-4u^3(1-tu\Phi)\ne0$, and where $tu\Phi=1\ne u^4$ we have $\partial_uf=-t\Phi\,(1-u^4)\ne0$, since $t\Phi=1/u$ there. As $\dd f=0$ where both factors vanish, we obtain $\Sing X_t=\{u^4=1,\ tu\Phi(x)=1,\ Y=0\}$.

Let $X_t^\circ=X_t\setminus\Sing X_t$ and $X_t^\flat=\{(u,x,Y)\in X_t : tu\Phi(x)\ne1\}$, an open subset of $X_t^\circ$. Put $\Omega_t=u\,\dd u\wedge\omega_0/Y$.
We write $\theta=\frac t4\,\partial_t$ for the derivation with respect to the parameter, acting on forms with $u$ and $x$ fixed; this is compatible with $\theta=z\,\dd/\dd z$ for $z=256t^4$.

\begin{lemma}\label{lem:forms}
$\Omega_t$ is a holomorphic $4$-form on $X_t^\circ$. For every $j\ge0$, $(1-tu\Phi)^j\,\theta^j\Omega_t$ is $\Omega_t$ times a polynomial in $tu\Phi$ with rational coefficients; in particular $\theta^j\Omega_t$ is holomorphic on $X_t^\flat$.
\end{lemma}

\begin{proof}
Away from $\{Y=0\}$ there is nothing to prove. Near a point of $X_t^\circ$ with $Y=0$ we have $\dd f\ne0$, and $2Y\,\dd Y=\partial_uf\,\dd u+\sum_{j\le3}\partial_{x_j}f\,\dd x_j$. If $\partial_uf\ne0$, then $(Y,x_1,x_2,x_3)$ are local coordinates and $\Omega_t=2u\,\dd Y\wedge\omega_0/\partial_uf$ is regular. Otherwise some $\partial_{x_j}f$ is nonzero, say $j=3$; then $(u,x_1,x_2,Y)$ are local coordinates and $\Omega_t=2u\,\dd u\wedge\frac{\dd x_1}{x_1}\wedge\frac{\dd x_2}{x_2}\wedge\dd Y/(x_3\partial_{x_3}f)$ is regular. The second assertion follows by induction on $j$, since $\theta$ acts on functions of $w=tu\Phi$ as $\frac w4\frac{\dd}{\dd w}$ and $\frac w4\frac{\dd}{\dd w}(1-w)^{-1/2}=\frac w8(1-w)^{-3/2}$.
\end{proof}

\subsection{The period}\label{subsec:period}

Since $0<(a)_n/n!\le1$ for $0<a\le1$, we have $0<a_n\le1$. Hence $F$ converges for $|z|<1$, and the left-hand side of Theorem~\ref{thm:main} equals $(P(\theta)F)(7^{-4})$.

\begin{lemma}\label{lem:period}
Let $|t|<1/4$. On $[0,1]\times\TR$ let $Y=\sqrt{1-u^4}\,\sqrt{1-tu\Phi(x)}$ with principal square roots, and orient $[0,1]\times\TR$ by $\dd u$ followed by the orientation of $\TR$. Then $\int_{[0,1]\times\TR}\Omega_t=\frac{\pi}{4}(2\pi\ii)^3F(256t^4)$.
\end{lemma}

\begin{proof}
For $0\le u\le1$ and $x\in\TR$ we have $|tu\Phi(x)|\le4|t|<1$, so
the binomial series $(1-tu\Phi)^{-1/2}=\sum_{m\ge0}\frac{(1/2)_m}{m!}(tu\Phi)^m$ converges uniformly on $[0,1]\times\TR$. The constant term of the Laurent polynomial $\Phi^m$ on $\TT$ vanishes unless $m=4n$, in which case it equals $(4n)!/n!^4$, because a monomial $x_1^{k_1}x_2^{k_2}x_3^{k_3}x_4^{k_4}$ is constant on $\TT$ only if $k_1=k_2=k_3=k_4$. Therefore
\begin{equation}\label{eq:torus-integral}
\int_{\TR}\frac{\omega_0}{\sqrt{1-tu\Phi}}=(2\pi\ii)^3\sum_{n\ge0}\frac{(\frac12)_{4n}}{n!^4}(tu)^{4n}.
\end{equation}
Substituting $w=u^2$ and then $w=\sin\varphi$ gives
$\int_0^1u^{4n+1}(1-u^4)^{-1/2}\,\dd u=\frac12\int_0^{\pi/2}\sin^{2n}\varphi\,\dd\varphi=\frac\pi4\frac{(1/2)_n}{n!}$. Together with Gauss's multiplication formula $(\frac12)_{4n}=4^{4n}(\frac18)_n(\frac38)_n(\frac58)_n(\frac78)_n$ this proves the lemma.
\end{proof}

\subsection{Symmetries}\label{subsec:symmetries}

The symmetric group $\Sy$ acts on $X_t$ by permuting $x_1,\dots,x_4$. Let $\iota(u,x,Y)=(u,x,-Y)$ be the covering involution, and let $\rho(u,x,Y)=(\ii u,-\ii x,Y)$, which preserves $X_t$ because $(\ii u)^4=u^4$, $(-\ii)^4=1$ and $(\ii u)\Phi(-\ii x)=u\Phi(x)$. The automorphisms $\iota$ and $\rho$ commute with each other and with $\Sy$; all of them preserve $X_t^\circ$ and $X_t^\flat$, and they generate a group $G\cong\Sy\times\mathbb{Z}/2\times\mathbb{Z}/4$. A transposition of two coordinates changes the sign of $\omega_0$ (for instance, exchanging $x_3$ and $x_4$ replaces $\dd x_3/x_3$ by $\dd x_4/x_4=-\sum_{j\le3}\dd x_j/x_j$), and $\rho^*(u\,\dd u)=-u\,\dd u$. Therefore
\begin{equation}\label{eq:Omega-characters}
\sigma^*\Omega_t=\sgn(\sigma)\,\Omega_t\ (\sigma\in\Sy),\qquad \iota^*\Omega_t=-\Omega_t,\qquad \rho^*\Omega_t=-\Omega_t,
\end{equation}
and the same holds for $\theta^j\Omega_t$, since these automorphisms do not involve $t$.

Let $\chi_0$ be the character of $\Sy\times\langle\iota\rangle$ given by $\chi_0(\sigma\iota^a)=\sgn(\sigma)(-1)^a$, and $e_{\chi_0}=\frac1{48}\sum_{g\in\Sy\times\langle\iota\rangle}\chi_0(g)\,g$ the corresponding idempotent. For a representation $V$ of $G$ we write $V^{\chi_0}=e_{\chi_0}V$. We use this for cohomology, with $g$ acting by pull-back, and for homology, with $g$ acting by push-forward. Since $\chi_0$ takes the values $\pm1$, in both cases $V^{\chi_0}$ is the subspace on which every $g\in\Sy\times\langle\iota\rangle$ acts by $\chi_0(g)$. As $\int_{g_*c}\alpha=\int_cg^*\alpha$, we have $\int_{e_{\chi_0}c}\alpha=\int_c e_{\chi_0}\alpha$. By~\eqref{eq:Omega-characters}, the classes of $\theta^j\Omega_t$ lie in $H^4(X_t^\flat,\C)^{\chi_0}$, and $\rho^*$ acts on them by $-1$.

\subsection{The cycle \texorpdfstring{$\gamma$}{gamma}}\label{subsec:gamma}

Fix $t$ with $|t|<1/4$. For $a\in\{\pm1,\pm\ii\}$ let $\Lambda_a^\pm$ be the images of
\[
[0,1]\times\TR\to X_t,\qquad (\varrho,x)\mapsto\Bigl(\varrho a,\ x,\ \pm\sqrt{1-\varrho^4}\,\sqrt{1-ta\varrho\Phi(x)}\Bigr),
\]
with principal square roots, oriented as $[0,1]\times\TR$. Put $\Lambda_a=\Lambda_a^+-\Lambda_a^-$ and $\gamma=\Lambda_1-\Lambda_\ii$. Thus $\Lambda_a$ runs over $\TR$ from $u=0$ to $u=a$ on the sheet with $Y=1$ at $u=0$, and back on the other sheet. In terms of these parametrisations, $\sigma\in\Sy$ maps $\Lambda_a^\pm$ onto itself by $(\varrho,x)\mapsto(\varrho,\sigma(x))$, which multiplies the orientation by $\sgn(\sigma)$. The involution $\iota$ maps $\Lambda_a^\pm$ onto $\Lambda_a^\mp$ by the identity, and $\rho$ maps $\Lambda_a^\pm$ onto $\Lambda_{\ii a}^\pm$ by $(\varrho,x)\mapsto(\varrho,-\ii x)$, which preserves the orientation.

\begin{lemma}\label{lem:gamma}
\begin{enumerate}
\item[(a)] $\gamma$ is a compact $4$-cycle contained in $X_t^\flat$.
\item[(b)] $\int_\gamma\theta^j\Omega_t=\pi(2\pi\ii)^3\,(\theta^jF)(256t^4)$ for all $j\ge0$. In particular, for $t=t_0=1/28$ the left-hand side of Theorem~\ref{thm:main} equals $(\pi(2\pi\ii)^3)^{-1}\int_\gamma P(\theta)\Omega_{t_0}$.
\item[(c)] $\sigma_*\gamma=\sgn(\sigma)\gamma$ for $\sigma\in\Sy$, $\iota_*\gamma=-\gamma$, and $\gamma+\rho_*\gamma+\rho^2_*\gamma+\rho^3_*\gamma=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) At $\varrho=1$ the two sheets meet, since $Y=0$ there, so $\partial\Lambda_a^+$ and $\partial\Lambda_a^-$ have the same component over $u=a$. Therefore
$\partial\Lambda_a=\TR\times\{(u,Y)=(0,-1)\}-\TR\times\{(u,Y)=(0,1)\}$, which does not depend on $a$, and $\partial\gamma=0$. On $\gamma$ we have $|tu\Phi|<1$, so $\gamma\subset X_t^\flat$.

(b) By these relations and \eqref{eq:Omega-characters}, $\int_{\Lambda_a^-}\theta^j\Omega_t=-\int_{\Lambda_a^+}\theta^j\Omega_t$ and $\int_{\Lambda_\ii}\theta^j\Omega_t=-\int_{\Lambda_1}\theta^j\Omega_t$, so $\int_\gamma\theta^j\Omega_t=4\int_{\Lambda_1^+}\theta^j\Omega_t$. On $\Lambda_1^+$ the integrand of $\theta^j\Omega_t$ is $(1-tu\Phi)^{-j}$ times a polynomial in $tu\Phi$ times that of $\Omega_t$ (Lemma~\ref{lem:forms}). The factor $1-tu\Phi$ is bounded away from $0$ locally uniformly in $|t|<1/4$, and the only singularity, $(1-u^4)^{-1/2}$, is integrable. We may therefore differentiate under the integral sign and obtain $\int_{\Lambda_1^+}\theta^j\Omega_t=\theta^j\int_{\Lambda_1^+}\Omega_t$. Now (b) follows from Lemma~\ref{lem:period}, and the last assertion from $256t_0^4=7^{-4}$.

(c) This follows from the same relations, since $\rho^k_*\gamma=\Lambda_{\ii^k}-\Lambda_{\ii^{k+1}}$ for all $k$.
\end{proof}

\section{The fibres}\label{sec:fibres}

\subsection{The threefolds \texorpdfstring{$Z_s$}{Z\_s}}\label{subsec:Zs}

Let $\mathcal P=\{s\in\C^*: 256s^4\ne1\}$. For $s\in \mathcal P$ let $Z_s=\{(x,v)\in\TT\times\C : v^2=1-s\Phi(x)\}$, $R_s=\{v=0\}\subset Z_s$, $U_s=Z_s\setminus R_s$ and $\eta_s=\omega_0/v$. The critical points of $\Phi$ on $\TT$ are the points $x_1=x_2=x_3=x_4=\zeta$ with $\zeta^4=1$, and the critical values are $4\zeta$; since $4\zeta s\ne1$, the surface $\{\Phi=1/s\}$ is smooth. Thus $Z_s$ is a smooth affine threefold, the double cover of $\TT$ branched along the surface $\{\Phi=1/s\}$, with ramification divisor $R_s$, and, by the argument of Lemma~\ref{lem:forms}, $\eta_s$ is a holomorphic $3$-form on $Z_s$. The group $\Sy$ and the involution $\iota(x,v)=(x,-v)$ act on $Z_s$, with $\sigma^*\eta_s=\sgn(\sigma)\eta_s$ and $\iota^*\eta_s=-\eta_s$. For a space with an action of $\iota$ we write $H^\bullet(-)^-$ and $H_\bullet(-)^-$ for the $\iota$-anti-invariant parts of its cohomology and homology.

The fibres of $X_t$ are of this form. Let $u\in\C$ with $u^4\ne1$ and $tu\in\mathcal P$, put $s=tu$, and let $\delta$ be a square root of $1-u^4$. Then
\begin{equation}\label{eq:fibre-identification}
Z_s\xrightarrow{\ \sim\ }\mathrm{pr}^{-1}(u),\qquad (x,v)\mapsto(u,x,\delta v),
\end{equation}
and this isomorphism maps $U_s$ onto $\mathrm{pr}^{-1}(u)\cap X_t^\flat$. Under it $\omega_0/Y$ corresponds to $\eta_s/\delta$, so over $\{u: u^4\ne1,\ tu\in\mathcal P\}$
\begin{equation}\label{eq:Omega-fibred}
\Omega_t=\frac{\dd u}{u}\wedge\frac{u^2}{\delta}\,\eta_{tu},
\end{equation}
where $\eta_{tu}/\delta=\omega_0/Y$ does not depend on the choice of $\delta$.

\subsection{Cohomology of the fibres}\label{subsec:fibre-cohomology}

Let $s\in\mathcal P$ and $\psi=1/s$. Let $\widetilde Z\subset\PP^4$ be the octic threefold $z_0^8+z_1^8+z_2^8+z_3^8+z_4^8=\psi\,(z_1z_2z_3z_4)^2$. The group $G_0=\{(\zeta_0,\dots,\zeta_4)\in\mu_8^5 : \zeta_1\zeta_2\zeta_3\zeta_4=\zeta_0^4\}/\mu_8$, with $\mu_8$ embedded diagonally, has order $512$ and acts on $\widetilde Z$ by $z_i\mapsto\zeta_iz_i$ ($0\le i\le4$). Let $B_i=\widetilde Z\cap\{z_i=0\}$ for $0\le i\le4$. Fix a square root of $\psi$. The map
\[
\widetilde Z\setminus(B_1\cup\dots\cup B_4)\to Z_s,\qquad x_i=\frac{z_i^8}{(z_1z_2z_3z_4)^2},\quad v=\frac{z_0^4}{\sqrt\psi\,z_1z_2z_3z_4},
\]
is $G_0$-invariant, finite and surjective, of degree $512=128\cdot4$: the map $(z_1:\dots:z_4)\mapsto(x_1,x_2,x_3)$ between tori has degree $\det\left(\begin{smallmatrix}6&-2&-2\\-2&6&-2\\-2&-2&6\end{smallmatrix}\right)=128$, and $z_0\mapsto v$ has degree $4$. Since the degree equals $|G_0|$ and $Z_s$ is normal, the map identifies $Z_s$ with the quotient of $\widetilde Z\setminus(B_1\cup\dots\cup B_4)$ by $G_0$, and $U_s$ with the quotient of $\widetilde Z\setminus(B_0\cup\dots\cup B_4)$. We put $\overline Z_s=\widetilde Z/G_0$, $\overline R_s=B_0/G_0$ and $\overline U_s=\overline Z_s\setminus\overline R_s$. Thus $\overline Z_s$ is a projective variety containing $Z_s$ as a dense open subset, $\overline R_s$ is the closure of $R_s$, and $U_s\subset\overline U_s$. The automorphism $\tilde\iota\colon z_0\mapsto e^{\pi\ii/4}z_0$ of $\widetilde Z$ commutes with $G_0$ and induces an automorphism of $\overline Z_s$ extending $\iota$, again denoted by $\iota$. Being quotients of smooth varieties by a finite group, $\overline Z_s$ and $\overline U_s$ are rational homology manifolds: Poincar\'e duality with rational coefficients holds for them, and their complex cohomology can be computed with $G_0$-invariant differential forms on $\widetilde Z$ and on $\widetilde Z\setminus B_0$.

\begin{proposition}\label{prop:fibre-cohomology}
Let $s\in \mathcal P$.
\begin{enumerate}
\item[(a)] $H^j(Z_s,\Q)^-=0$ for $j\ne3$, and $\dim H^3(Z_s,\Q)^-=4$.
\item[(b)] The restriction maps $H^j(Z_s,\Q)^-\to H^j(U_s,\Q)^-$ and $H^j(\overline U_s,\Q)^-\to H^j(U_s,\Q)^-$ are isomorphisms for all $j$.
\item[(c)] The families $\{Z_s\}$, $\{U_s\}$ and $\{\overline U_s\}$, $s\in\mathcal P$, are locally trivial.
\end{enumerate}
\end{proposition}

\begin{proof}
We first show that $\widetilde Z$ is smooth and that $B_0+\dots+B_4$ is a simple normal crossing divisor. At a singular point of $\widetilde Z$ we would have $z_0=0$ and $4z_i^8=\psi\,(z_1z_2z_3z_4)^2$ for $i=1,\dots,4$ (if some $z_i$ with $i\ge1$ vanished, the vanishing of the partial derivatives would force all coordinates to vanish); multiplying these four equations gives $\psi^4=256$, which is excluded. So $\widetilde Z$ is smooth, and the same computation shows that $B_0$ is smooth. For $\emptyset\ne I\subset\{1,\dots,4\}$ the intersection $B_I=\bigcap_{i\in I}B_i$ is the Fermat variety $z_0^8+\sum_{j\in\{1,\dots,4\}\setminus I}z_j^8=0$, because the right-hand side of the equation of $\widetilde Z$ vanishes there, and $B_I\cap B_0$ is the Fermat variety $\sum_{j\in\{1,\dots,4\}\setminus I}z_j^8=0$ in $\{z_0=0\}$. At points of $B_I$ the differential of the equation of $\widetilde Z$ is $8\sum_{j\in\{0,\dots,4\}\setminus I}z_j^7\,\dd z_j$; it is linearly independent of the $\dd z_i$ with $i\in I$, and also of $\dd z_0$ at points of $B_0$. Therefore $B_0+\dots+B_4$ is a simple normal crossing divisor whose strata are smooth; apart from $\widetilde Z$ and $B_0$, they do not depend on $\psi$.

As $\psi$ varies, the pairs $(\widetilde Z,B_0+\dots+B_4)$ form a family over $\{\psi\in\C^*:\psi^4\ne256\}$ of smooth projective varieties with simple normal crossing divisors, all of whose strata form smooth proper families. By Ehresmann's theorem for such pairs, a special case of Thom's first isotopy lemma \cite{Mather2012}, this family is locally trivial, and by using vector fields tangent to all strata and invariant under $G_0$ and $\tilde\iota$ (obtained by averaging) the trivialisations can be chosen equivariant. Passing to the quotients, we obtain (c).

Since $G_0$ is finite, the rational cohomology of $Z_s$, $U_s$ and $\overline U_s$ is the $G_0$-invariant part of the cohomology of the complements in $\widetilde Z$ of $B_1\cup\dots\cup B_4$, of $B_0\cup\dots\cup B_4$ and of $B_0$, respectively, with $\iota$ acting through $\tilde\iota$. On $B_i$ ($1\le i\le4$) the automorphism $\tilde\iota$ agrees with the element of $G_0$ given by $\zeta_i=-1$, $\zeta_0=e^{\pi\ii/4}$ and $\zeta_j=1$ for the other $j$; hence $\tilde\iota$ acts trivially on the $G_0$-invariant cohomology of every $G_0$-stable locally closed subset of $B_i$. The same holds for $B_0$, which $\tilde\iota$ fixes pointwise. Now remove the divisors one at a time, at each step the part of $B_i$ not yet removed, and use the Gysin sequences. These are compatible with $G_0$ and $\tilde\iota$, which act holomorphically and so preserve the orientations of normal bundles. Since taking the part on which $G_0$ acts trivially and $\tilde\iota$ acts by $-1$ is exact, all restriction maps between the cohomology of $\widetilde Z$ and that of the complements above induce isomorphisms on these parts. This proves (b), and it shows that $H^j(Z_s,\Q)^-\cong H^j(\widetilde Z,\Q)^{G_0,\,\tilde\iota=-1}$.

By the Lefschetz hyperplane theorem and Poincar\'e duality \cite{AndreottiFrankel1959}, for $j\ne3$ the group $H^j(\widetilde Z,\Q)$ is zero or spanned by a power of the hyperplane class, which is invariant under $G_0$ and $\tilde\iota$, as these are induced by linear automorphisms of $\PP^4$. Therefore $H^j(Z_s,\Q)^-=0$ for $j\ne3$.

To compute the dimension, we use Euler characteristics. For fixed $(x_1,x_2)$ the equation $\Phi=\psi$ reads $x_3^2-(\psi-x_1-x_2)x_3+(x_1x_2)^{-1}=0$, whose roots are nonzero. So the projection to $(x_1,x_2)$ exhibits the surface $\{\Phi=\psi\}\cong R_s$ as a double cover of $(\C^*)^2$ branched along the curve $x_1x_2(\psi-x_1-x_2)^2=4$. On this curve $w=(\psi-x_1-x_2)/2$ is nonzero, $x_1+x_2=\psi-2w$ and $x_1x_2=w^{-2}$; so the curve is a double cover of $\C^*_w$ branched at the roots of $w^2(\psi-2w)^2-4$. These roots are nonzero, and they are distinct because the discriminant of this quartic is $4096(\psi^4-256)\ne0$. Thus the curve has Euler characteristic $-4$, so that $\chi(R_s)=2\chi\bigl((\C^*)^2\bigr)+4=4$ and $\chi(Z_s)=2\chi(\TT)-\chi(R_s)=-4$. Since $Z_s/\iota\cong\TT$, the $\iota$-invariant part of $H^\bullet(Z_s,\Q)$ is $H^\bullet(\TT,\Q)$, whose Euler characteristic is $0$. Therefore $\sum_j(-1)^j\dim H^j(Z_s,\Q)^-=\chi(Z_s)=-4$, and since only $j=3$ contributes, $\dim H^3(Z_s,\Q)^-=4$.
\end{proof}

\subsection{The Picard--Fuchs equation}\label{subsec:PF}

On the family $\{U_s\}_{s\in \mathcal P}$ we differentiate forms with respect to $s$ keeping $x$ fixed, and write $\vartheta=s\,\partial_s$. Let
\[
\Lop=\vartheta^4-256s^4\Bigl(\vartheta+\frac12\Bigr)\Bigl(\vartheta+\frac32\Bigr)\Bigl(\vartheta+\frac52\Bigr)\Bigl(\vartheta+\frac72\Bigr).
\]
In terms of $\lambda=256s^4$ and $D_\lambda=\lambda\,\dd/\dd\lambda=\frac14\vartheta$, this is $256$ times the hypergeometric operator $D_\lambda^4-\lambda\prod_{\alpha}(D_\lambda+\alpha)$, where $\alpha$ runs over $\{\frac18,\frac38,\frac58,\frac78\}$.

Put $q_i=sx_i$ for $1\le i\le4$, $p_k=\sum_{i=1}^4q_i^k$ (so that $p_1=1-v^2$ on $Z_s$), $g=\frac13(16+232p_1+1492p_1^2)-480p_2$ and
\[
N_i=g\Bigl(q_i-\frac{p_1}4\Bigr)-(64+976p_1)\Bigl(q_i^2-\frac{p_2}4\Bigr)+960\Bigl(q_i^3-\frac{p_3}4\Bigr)\qquad(1\le i\le4),
\]
and let $\beta_s=V\lrcorner\,\omega_0$ be the contraction of $\omega_0$ with the vector field $V=\sum_{i=1}^4\frac{N_i}{8v^7}\,x_i\frac{\partial}{\partial x_i}$. Since $\sum_iN_i=0$, $V$ is tangent to $\TT$, and in the coordinates $x_1,x_2,x_3$
\[
\beta_s=\frac1{8v^7}\Bigl(N_1\frac{\dd x_2}{x_2}\wedge\frac{\dd x_3}{x_3}-N_2\frac{\dd x_1}{x_1}\wedge\frac{\dd x_3}{x_3}+N_3\frac{\dd x_1}{x_1}\wedge\frac{\dd x_2}{x_2}\Bigr).
\]

\begin{proposition}\label{prop:PF}
On $U_s$ we have $\Lop\eta_s=\dd\beta_s$. The form $\beta_s$ satisfies $\sigma^*\beta_s=\sgn(\sigma)\beta_s$ for $\sigma\in\Sy$ and $\iota^*\beta_s=-\beta_s$. The forms $\vartheta^j\eta_s$ ($j\ge0$) and $\beta_s$ extend to holomorphic forms on $\overline U_s$, and $\Lop\eta_s=\dd\beta_s$ holds on $\overline U_s$.
\end{proposition}

\begin{proof}
Let $f(q)=(1-q_1-q_2-q_3-q_4)^{-1/2}$, regarded as a function of four independent variables, and $\vartheta_i=q_i\partial/\partial q_i$. On $U_s$, with $q_i=sx_i$, the operator $\vartheta$ acts on functions of $q$ as $\vartheta_1+\vartheta_2+\vartheta_3+\vartheta_4$, and for $j\le3$ the vector field $x_j\partial/\partial x_j$ acts as $\vartheta_j-\vartheta_4$. Expanding $f=\sum_m\frac{(1/2)_m}{m!}p_1^m$ gives $\prod_{k=1}^4(\sum_i\vartheta_i+k-\frac12)f=\frac{105}{16}(1-p_1)^{-9/2}$, while $\vartheta_1\vartheta_2\vartheta_3\vartheta_4f=q_1q_2q_3q_4\,\partial_1\partial_2\partial_3\partial_4f=\frac{105}{16}\,q_1q_2q_3q_4(1-p_1)^{-9/2}$. Since $q_1q_2q_3q_4=s^4$ on $U_s$, it follows that $\Lop(1/v)=\bigl[\bigl((\sum_i\vartheta_i)^4-256\vartheta_1\vartheta_2\vartheta_3\vartheta_4\bigr)f\bigr]_{q=sx}$.

For indeterminates $y_1,\dots,y_4$ let $\bar y=\frac14\sum y_i$, $d_i=y_i-\bar y$, $M_k=\sum_id_i^k$, and
\[
W_i=(128\bar y^2-32M_2)\,d_i-\frac{256}{3}\,\bar y\Bigl(d_i^2-\frac{M_2}4\Bigr)+64\Bigl(d_i^3-\frac{M_3}4\Bigr).
\]
Then $\sum_iW_i=0$ and
\begin{equation}\label{eq:poly-identity}
\Bigl(\sum_iy_i\Bigr)^4-256\,y_1y_2y_3y_4=\sum_{i=1}^4y_iW_i=\sum_{i=1}^3(y_i-y_4)W_i .
\end{equation}
Since $\sum_id_i=0=\sum_iW_i$, the middle term of \eqref{eq:poly-identity} equals $\sum_id_iW_i=128\bar y^2M_2-32M_2^2-\frac{256}3\bar yM_3+64M_4$. On the other hand, the elementary symmetric functions of the $d_i$ are $0$, $-\frac{M_2}2$, $\frac{M_3}3$ and $\frac{M_2^2}8-\frac{M_4}4$, so $256\bar y^4-256\prod_i(\bar y+d_i)$ equals the same expression.

Since $f$ depends on $q$ only through $p_1$, we have $\vartheta_if=q_if'$, $\vartheta_j\vartheta_if=\delta_{ij}q_if'+q_iq_jf''$ and
\[
\vartheta_k\vartheta_j\vartheta_if=\delta_{ij}\delta_{ik}q_if'+(\delta_{ij}q_iq_k+\delta_{ik}q_iq_j+\delta_{jk}q_iq_j)f''+q_iq_jq_kf''',
\]
where $f',f'',f'''$ are the derivatives with respect to $p_1$, namely $\frac12(1-p_1)^{-3/2}$, $\frac34(1-p_1)^{-5/2}$ and $\frac{15}8(1-p_1)^{-7/2}$. Inserting these into the cubic polynomial $W_i$ and collecting terms, one finds $W_i(\vartheta_1,\dots,\vartheta_4)f=N_i/(8(1-p_1)^{7/2})$, which becomes $N_i/(8v^7)$ at $q=sx$. By \eqref{eq:poly-identity}, $\Lop(1/v)=\sum_{j=1}^3x_j\partial_{x_j}\bigl(N_j/(8v^7)\bigr)$, and this equals the coefficient of $\omega_0$ in $\dd\beta_s$. Hence $\Lop\eta_s=\dd\beta_s$.

The permutation $\sigma$ permutes the functions $N_i/(8v^7)$ and the vector fields $x_i\partial/\partial x_i$ in the same way, so $\sigma_*V=V$ and $\sigma^*\beta_s=\sgn(\sigma)\beta_s$. The involution $\iota$ changes the sign of $v^{-7}$ and fixes the $N_i$, so $\iota^*\beta_s=-\beta_s$.

The pull-backs of $\vartheta^j\eta_s$ and $\beta_s$ to $\widetilde Z\setminus B_0$ are holomorphic. By symmetry it suffices to check this in the chart $z_4=1$. There $z_1,z_2,z_3$ are local coordinates on $\widetilde Z\setminus B_0$, since the derivative of the equation of $\widetilde Z$ with respect to $z_0$ does not vanish. As $\dd x_i/x_i=6\,\dd z_i/z_i-2\sum_{j\ne i}\dd z_j/z_j$ ($i,j\le3$), we have $\omega_0=128\,\dd z_1\wedge\dd z_2\wedge\dd z_3/(z_1z_2z_3)$ and $\eta_s=128\sqrt\psi\,\dd z_1\wedge\dd z_2\wedge\dd z_3/z_0^4$. By induction on $j$, as in Lemma~\ref{lem:forms}, $\vartheta^j\eta_s/\eta_s$ is $(1-s\Phi)^{-j}=v^{-2j}$ times a polynomial of degree at most $j$ in $s\Phi=1-v^2$, hence a polynomial in $v^{-2}=\psi(z_1z_2z_3)^2/z_0^8$. Finally, $N_i$ is a polynomial of degree at most $3$ in the $q_j=sz_j^8/(z_1z_2z_3)^2$ (where $z_4=1$), so $N_i/v^7$ is a polynomial in $z_1,z_2,z_3$ divisible by $z_1z_2z_3$, divided by $z_0^{28}$. This cancels the denominators of the forms $\frac{\dd z_k}{z_k}\wedge\frac{\dd z_l}{z_l}$, of which $\beta_s$ is a linear combination.
\end{proof}

\subsection{Monodromy}\label{subsec:monodromy}

By Proposition~\ref{prop:fibre-cohomology}(c), the groups $\VV_s=H^3(U_s,\Q)^-$ form a local system $\VV$ on $\mathcal P$. For $0\le j\le3$ let $E_j(s)=[\vartheta^j\eta_s]\in H^3(U_s,\C)^-$.

\begin{lemma}\label{lem:monodromy}
\begin{enumerate}
\item[(a)] For $0<|s|<1/4$ let $c_\TT(s)$ be the lift $x\mapsto\bigl(x,\sqrt{1-s\Phi(x)}\bigr)$ of $\TR$ to $U_s$ (principal square root), oriented as $\TR$. Then
\[
\int_{c_\TT(s)}\eta_s=(2\pi\ii)^3\sum_{n\ge0}b_n\lambda^n,\qquad b_n=\frac{(\frac18)_n(\frac38)_n(\frac58)_n(\frac78)_n}{n!^4}.
\]
\item[(b)] For every $s\in \mathcal P$ the classes $E_0(s),\dots,E_3(s)$ form a basis of $H^3(U_s,\C)^-$, and $\Lop E_0=0$.
\item[(c)] $\Sy$ acts on $H^3(U_s,\Q)^-$ by the sign character.
\item[(d)] The local system $\VV$ is the pull-back, under $s\mapsto\lambda=256s^4$, of a local system on $\PP^1\setminus\{0,1,\infty\}$ whose monodromy representation is irreducible.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) follows from \eqref{eq:torus-integral}, with $tu$ replaced by $s$, and Gauss's multiplication formula.

The isomorphisms $Z_s\to Z_{\ii s}$, $(x,v)\mapsto(-\ii x,v)$, map $\eta_s$ to $\eta_{\ii s}$ and commute with $\iota$ and with $\vartheta$. Therefore the family $\{U_s\}$ descends to the $\lambda$-line, and so do $\VV$ and the classes $E_j$. For a flat family of cycles $c$ the period $\int_c\eta_s$ is annihilated by $\Lop$ (Proposition~\ref{prop:PF}). The span of these periods is stable under monodromy, and it is nonzero by (a). Since none of $\frac18,\frac38,\frac58,\frac78$ is an integer, the hypergeometric local system is irreducible by the criterion of Beukers and Heckman \cite{BeukersHeckman1989}, so the periods span the full four-dimensional solution space.

(b) $\Lop E_0=[\dd\beta_s]=0$. Suppose $\sum_jc_jE_j(s_0)=0$ with constants $c_j$. Then $\sum_jc_j(\vartheta^jy)(s_0)=0$ for every period $y$, hence for every solution $y$ of $\Lop y=0$. Since the Wronskian of $\Lop$ does not vanish at $s_0\in \mathcal P$, all $c_j$ vanish. As $\dim H^3(U_s)^-=4$ (Proposition~\ref{prop:fibre-cohomology}), the $E_j$ form a basis.

(c) Since $\sigma$ commutes with $\vartheta$, each $E_j$ transforms by $\sgn$, and the $E_j$ span $H^3(U_s,\C)^-$ by (b).

(d) By (b) and duality, the period map $c\mapsto(\int_cE_j)_{j}$ is an isomorphism from $H_3(U_s,\C)^-$ onto the solution space of the hypergeometric equation, compatible with monodromy. Hence the descended local system is dual to the hypergeometric local system, which is irreducible, as shown above.
\end{proof}

\subsection{Normalisation of the intersection form}\label{subsec:intersection-form}

Let
\[
\sfB(\lambda)=\begin{pmatrix}0&-\frac{11}2\lambda&-4\lambda&1-\lambda\\ \frac{11}2\lambda&0&-(1-\lambda)&0\\ 4\lambda&1-\lambda&0&0\\ -(1-\lambda)&0&0&0\end{pmatrix},\qquad \kappa=128\,(2\pi\ii)^3 .
\]
For $c\in H_3(U_s,\Q)^-$ write $\boldsymbol\varpi_c=\bigl(\int_cE_0,\dots,\int_cE_3\bigr)^{\mathsf T}$ and $\bfE=(E_0,E_1,E_2,E_3)^{\mathsf T}$.

\begin{proposition}\label{prop:intersection-form}
For $s\in \mathcal P$ and $c,c'\in H_3(U_s,\Q)^-$,
\begin{equation}\label{eq:intersection-form}
\boldsymbol\varpi_c^{\mathsf T}\,\sfB(\lambda)\,\boldsymbol\varpi_{c'}=-\kappa\,(c\cdot c').
\end{equation}
In particular the intersection form on $H_3(U_s,\Q)^-$ is nondegenerate. The class $\PD(c)\in H^3(U_s,\C)^-$, characterised by $\int_{c'}\PD(c)=c\cdot c'$ for all $c'$, is
\begin{equation}\label{eq:PD-formula}
\PD(c)=-\kappa^{-1}\,\boldsymbol\varpi_c^{\mathsf T}\,\sfB(\lambda)\,\bfE .
\end{equation}
\end{proposition}

\begin{proof}
\emph{Step 1: flatness.} Since $\prod_{k=1}^4(\vartheta+k-\frac12)=\vartheta^4+8\vartheta^3+\frac{43}2\vartheta^2+22\vartheta+\frac{105}{16}$, the relation $\Lop E_0=0$ reads $\vartheta\bfE=\sfM\bfE$, where $\sfM$ is the companion matrix with rows $(0,1,0,0)$, $(0,0,1,0)$, $(0,0,0,1)$ and $\frac{\lambda}{1-\lambda}\bigl(\frac{105}{16},22,\frac{43}2,8\bigr)$. A direct computation, using $\vartheta\lambda=4\lambda$, shows
\begin{equation}\label{eq:B-flat}
\vartheta\sfB+\sfM^{\mathsf T}\sfB+\sfB\sfM=0 .
\end{equation}
For flat families of cycles we have $\vartheta\boldsymbol\varpi_c=\sfM\boldsymbol\varpi_c$, so $\boldsymbol\varpi_c^{\mathsf T}\sfB\boldsymbol\varpi_{c'}$ is locally constant.

\emph{Step 2: proportionality.} The isomorphisms $Z_s\cong Z_{\ii s}$ from the proof of Lemma~\ref{lem:monodromy} are holomorphic and preserve intersection numbers, and $\sfB$ depends only on $\lambda$. So both sides of \eqref{eq:intersection-form} are alternating bilinear forms on $H_3(U_s,\C)^-$ that are invariant under the monodromy of the descended local system. The left-hand side is nondegenerate, because $\det\sfB=(1-\lambda)^4$ and the period map is an isomorphism. By irreducibility (Lemma~\ref{lem:monodromy}(d)) and Schur's lemma, the intersection form is a constant multiple of it. We determine the constant near $\lambda=1$, for real $s$.

\emph{Step 3: two cycles near $\lambda=1$.} Let $0<s<1/4$, $a=1-4s$ and $\varepsilon=1-\lambda=4a+O(a^2)$. Let $c_\TT$ be the cycle of Lemma~\ref{lem:monodromy}(a); its period is $\varpi_\TT=\int_{c_\TT}\eta_s=(2\pi\ii)^3\sum_nb_n\lambda^n$. The cycle $c_\TT$ is not $\iota$-anti-invariant, but since $\iota^*\eta_s=-\eta_s$ and $\iota$ preserves intersection numbers, its projection $\frac12(c_\TT-\iota_*c_\TT)$ has the same periods as $c_\TT$ and the same intersection number with every $\iota$-anti-invariant cycle. We may therefore work with $c_\TT$ itself.

At $\lambda=1$ the fibre acquires an ordinary double point at $x_1=x_2=x_3=x_4=1$, $v=0$. Write $x_j=e^{\xi_j}$ for $j\le3$. Then $\Phi(e^\xi)=4+\frac12\xi^{\mathsf T}\mathsf{H}\xi+O(|\xi|^3)$ with $\mathsf H=I+\mathbf 1\mathbf 1^{\mathsf T}$ and $\det\mathsf H=4$. By Taylor's formula with integral remainder, $\frac14(\Phi(e^\xi)-4)=\xi^{\mathsf T}\mathsf K(\xi)\xi$, where $\mathsf K(\xi)$ is real analytic, symmetric, and positive definite for small real $\xi$, with $\mathsf K(0)=\mathsf H/8$. Consequently $y=\mathsf K(\xi)^{1/2}\xi$ are real-analytic coordinates near $\xi=0$ with $\frac14(\Phi(e^{\xi})-4)=|y|^2$ and $\dd\xi_1\wedge\dd\xi_2\wedge\dd\xi_3=J(y)\,\dd y_1\wedge\dd y_2\wedge\dd y_3$, where $J(0)=\det(\mathsf H/8)^{-1/2}=8\sqrt2$. For real $\xi$ the equation of the fibre becomes $v^2=a-(1-a)|y|^2$. The vanishing cycle $c_{\rm van}$ consists of the two sheets $v=\pm\sqrt{a-(1-a)|y|^2}$ over the ball $|y|^2\le a/(1-a)$ in real $\xi$-space, the upper sheet oriented by $\dd\xi_1\wedge\dd\xi_2\wedge\dd\xi_3$ and the lower one by the opposite orientation. It is an embedded $3$-sphere with $\iota_*c_{\rm van}=-c_{\rm van}$, and the two sheets contribute equally to its period, so that
\[
\varpi_{\rm van}=\int_{c_{\rm van}}\eta_s=2\int_{|y|^2\le\frac a{1-a}}\frac{J(y)\,\dd^3y}{\sqrt{a-(1-a)|y|^2}}=16\sqrt2\,\pi^2a+O(a^2)=4\sqrt2\,\pi^2\varepsilon+O(\varepsilon^2).
\]
Here we substituted $y=\sqrt{a/(1-a)}\,w$ and used that the linear term of $J$ integrates to zero and that $\int_{|w|\le1}(1-|w|^2)^{-1/2}\,\dd^3w=\pi^2$. The sphere $c_{\rm van}$ lies in $Z_s$ but meets $R_s$. By Proposition~\ref{prop:fibre-cohomology}(b) and duality, its class is the image of a unique class in $H_3(U_s,\Q)^-$, again denoted by $c_{\rm van}$, which has the same intersection number with $c_\TT\subset U_s$ and, as $\eta_s$ is holomorphic on $Z_s$, the same $\eta_s$-period.

The cycles meet only at $\xi=0$ on the upper sheet: $c_\TT$ is contained in $\{\re\xi=0\}$ near this point, and $c_{\rm van}$ in $\{\im\xi=0\}$. There $(\partial_{\re\xi_1},\partial_{\re\xi_2},\partial_{\re\xi_3})$ and $(\partial_{\im\xi_1},\partial_{\im\xi_2},\partial_{\im\xi_3})$ are oriented bases of the tangent spaces of $c_{\rm van}$ and $c_\TT$. The first followed by the second differs from the complex orientation $(\re\xi_1,\im\xi_1,\re\xi_2,\im\xi_2,\re\xi_3,\im\xi_3)$ by a permutation with three inversions, so $c_{\rm van}\cdot c_\TT=-1$.

\emph{Step 4: expansions at $\lambda=1$.} The local exponents of $\Lop$ at $\lambda=1$ are $0,1,1,2$. The Frobenius method shows that near $\varepsilon=0$ the solutions of $\Lop y=0$ are spanned by three power series with leading terms $1$, $\varepsilon$, $\varepsilon^2$ and one solution of the form $f\log\varepsilon+\tilde f$, where $f$ and $\tilde f$ are holomorphic at $0$. Here $f$ is itself a solution, determined up to a constant factor by the requirement that such an $\tilde f$ exists; normalised by $f=\varepsilon+O(\varepsilon^2)$, it is $f=\varepsilon+\frac{43}{64}\varepsilon^2+O(\varepsilon^3)$, as one finds by inserting $f\log\varepsilon+\tilde f$ into $\Lop y=0$ and comparing the coefficients of $\varepsilon^k\log\varepsilon$ and $\varepsilon^k$ for $k\le2$. The local monodromy $T_1$ maps $f\log\varepsilon+\tilde f$ to itself plus $2\pi\ii f$. On the other hand, by the Picard--Lefschetz formula \cite[\S3.2]{Voisin2003}, applied to the family $\{Z_s\}$, and Proposition~\ref{prop:fibre-cohomology}(b), $(T_1-1)c$ is a multiple of $c_{\rm van}$ for every cycle $c$, so $T_1-1$ maps every period into $\C\,\varpi_{\rm van}$. The formula applies here: the total space $\{v^2=1-s\Phi(x)\}$ is smooth, $s$ has a nondegenerate critical point at the node, and near $s=1/4$ the family is topologically trivial away from the node, because the singular points of $\widetilde Z$ for $\psi=4$ satisfy $z_1z_2z_3z_4\ne0$ and the strata of $B_1+\dots+B_4$ do not depend on $\psi$. Hence $\varpi_{\rm van}$ is proportional to $f$, and by the computation above $\varpi_{\rm van}=\alpha_{\rm van}f$ with $\alpha_{\rm van}=4\sqrt2\,\pi^2$.
By Stirling's formula and the reflection formula, $b_n=(1+O(n^{-1}))\,n^{-2}/\bigl(\Gamma(\tfrac18)\Gamma(\tfrac38)\Gamma(\tfrac58)\Gamma(\tfrac78)\bigr)=(1+O(n^{-1}))/(2\sqrt2\,\pi^2n^2)$. Comparing with $\mathrm{Li}_2(1-\varepsilon)=\frac{\pi^2}6+\varepsilon\log\varepsilon-\varepsilon+O(\varepsilon^2\log\varepsilon)$, and noting that a power series with coefficients $O(n^{-3})$ has a continuous derivative up to $\lambda=1$, we find that the coefficient of $\varepsilon\log\varepsilon$ in $\varpi_\TT$ is $\alpha_\TT=(2\pi\ii)^3/(2\sqrt2\,\pi^2)=-2\sqrt2\,\pi\ii$.
Thus $\varpi_\TT=\alpha_\TT f\log\varepsilon+g_\TT(\varepsilon)$ with $g_\TT$ holomorphic.

\emph{Step 5: the constant.} Put $y=\varpi_{\rm van}$ and $z=\varpi_\TT$. In terms of $\varepsilon$ we have $\vartheta=-4(1-\varepsilon)\,\dd/\dd\varepsilon$, and as $\varepsilon\to0$
\begin{gather*}
y=\alpha_{\rm van}\varepsilon+O(\varepsilon^2),\qquad \vartheta y=-4\alpha_{\rm van}+O(\varepsilon),\\
\vartheta^2y=\tfrac{11}2\alpha_{\rm van}+O(\varepsilon),\qquad \vartheta^3y=O(1),\\
z=z_*+O(\varepsilon\log\varepsilon),\qquad \vartheta z=-4\alpha_\TT\log\varepsilon+O(1),\\
\vartheta^2z=\frac{16\alpha_\TT}{\varepsilon}+O(\log\varepsilon),\qquad \vartheta^3z=\frac{64\alpha_\TT}{\varepsilon^2}+O\Bigl(\frac1\varepsilon\Bigr);
\end{gather*}
here $z_*$ is the value of $\varpi_\TT$ at $\lambda=1$, and the value $\vartheta^2y(0)=\frac{11}2\alpha_{\rm van}$ uses the coefficient $\frac{43}{64}$. In the expansion
\[
\boldsymbol\varpi_{c_{\rm van}}^{\mathsf T}\sfB\,\boldsymbol\varpi_{c_\TT}=y\Bigl(-\tfrac{11}2\lambda\vartheta z-4\lambda\vartheta^2z+\varepsilon\vartheta^3z\Bigr)+\vartheta y\Bigl(\tfrac{11}2\lambda z-\varepsilon\vartheta^2z\Bigr)+\vartheta^2y\bigl(4\lambda z+\varepsilon\vartheta z\bigr)-\varepsilon z\,\vartheta^3y
\]
the terms $\tfrac{11}2\lambda\,\vartheta y\,z$ and $4\lambda\,\vartheta^2y\,z$ tend to $-22\alpha_{\rm van}z_*$ and $22\alpha_{\rm van}z_*$, the terms $-4\lambda y\,\vartheta^2z$, $\varepsilon y\,\vartheta^3z$ and $-\varepsilon\,\vartheta y\,\vartheta^2z$ tend to $-64\alpha_{\rm van}\alpha_\TT$, $64\alpha_{\rm van}\alpha_\TT$ and $64\alpha_{\rm van}\alpha_\TT$, and the remaining three terms tend to $0$. Since the left-hand side is constant, it equals $64\,\alpha_{\rm van}\alpha_\TT=-1024\pi^3\ii=\kappa$.
Together with $c_{\rm van}\cdot c_\TT=-1$ this proves \eqref{eq:intersection-form}.

\emph{Step 6: Poincar\'e duals.} Nondegeneracy follows from \eqref{eq:intersection-form}. For $c'\in H_3(U_s,\Q)^-$ the right-hand side of \eqref{eq:PD-formula} has period $-\kappa^{-1}\boldsymbol\varpi_c^{\mathsf T}\sfB\boldsymbol\varpi_{c'}=c\cdot c'$ over $c'$. Since $H^3(U_s,\C)^-$ is dual to $H_3(U_s,\C)^-$, this proves \eqref{eq:PD-formula}.
\end{proof}

By Proposition~\ref{prop:fibre-cohomology}(b), the inclusion induces an isomorphism $H_3(U_s,\Q)^-\to H_3(\overline U_s,\Q)^-$, compatible with intersection numbers and with the periods of the forms $E_j$, which are defined on $\overline U_s$ by Proposition~\ref{prop:PF}. Therefore \eqref{eq:intersection-form} and \eqref{eq:PD-formula} also hold for $c,c'\in H_3(\overline U_s,\Q)^-$, with $\PD(c)\in H^3(\overline U_s,\C)^-$.

\section{The surface}\label{sec:surface}

\subsection{A family of totally tangent curves}\label{subsec:curves}

Let $E$ be the elliptic curve with affine equation $h^2=LT$, where $T=2L^2-3L+2$. On $E$ we use the functions $D=L^2-L+1$, $A=D-h$, $u=\ii h/L$ and $k=7(L-h)^2/(L^2Dh^2)$, which satisfy
\begin{equation}\label{eq:E-identities}
\begin{gathered}
(L-h)^2=2LA,\qquad L+L^{-1}=\frac{3-u^2}{2},\qquad 1-u^4=-\frac{4(L-1)^2D}{L^2},\\
A^2=L^4+1-2Dh .
\end{gathered}
\end{equation}
The first follows from $h^2=LT$, the second and third from $u^2=-h^2/L^2=-T/L$ and $1-u^4=(L^2-T^2)/L^2$, and the fourth from $D^2+h^2=L^4+1$. For a variable $r$ put
\[
P_0=r(r+1)(r+L),\qquad Q=\frac{r^4}{L^2}+\frac{2(L+1)r^3}{Lh}+\Bigl(\frac7h-\frac1L\Bigr)r^2+\frac{2(L+1)r}{h}+1,
\]
and $w_1=A^2/(2L^4Dh)$, $w_2=A^2/(2Dh)$, $w_3=-1/(2Dh)$, $w_4=-1/(2L^4Dh)$.

\begin{lemma}\label{lem:key}
In $\C(E)[r]$ we have
\[
kP_0^2-Q^2=w_1r^8+w_2+w_3(r+1)^8+w_4(r+L)^8 .
\]
\end{lemma}

\begin{proof}
Multiplying by $2L^4Dh^2$ and using $(L-h)^2=2LA$, we can write the identity as
\[
28L^3AP_0^2-hA^2r^8-L^4hA^2+L^4h(r+1)^8+h(r+L)^8=2D\hat Q^2,
\]
where $\hat Q=L^2hQ=hr^4+2L(L+1)r^3+(7L^2-Lh)r^2+2L^2(L+1)r+L^2h$. Both sides are polynomials of degree $8$ in $r$ with coefficients in $\mathbb{Z}[L,h]$, and both are unchanged under $F(r)\mapsto L^{-4}r^8F(L/r)$: this holds for $P_0^2$ and $\hat Q^2$ because $P_0(L/r)=L^2r^{-3}(r+1)(r+L)$ and $\hat Q(L/r)=L^2r^{-4}\hat Q(r)$, and the substitution exchanges $hA^2r^8$ with $L^4hA^2$ and $L^4h(r+1)^8$ with $h(r+L)^8$. It therefore suffices to compare the coefficients of $r^8,\dots,r^4$. Reducing with $h^2=LT$ and $A^2=L^4+1-2Dh$, one finds that on both sides they are
\begin{gather*}
2Dh^2,\quad 8L(L^3+1)h,\quad 28L^2D(L+h),\quad 56L^3(L^3+1),\\
28L^3\bigl(L^4+3L^3-2L^2+3L+1-Dh\bigr).
\end{gather*}
For example, on the left the coefficients of $r^8$ and $r^7$ are $h(L^4+1-A^2)=2Dh^2$ and $8h(L^4+L)=8L(L^3+1)h$, and on the right they are $2Dh^2$ and $2D\cdot2h\cdot2L(L+1)=8L(L^3+1)h$.
\end{proof}

For $e=(L,h)\in E$ with $L\notin\{0,1,\infty\}$ and $r\in\C\setminus\{0,-1,-L\}$ define
\begin{equation}\label{eq:parametrisation}
\begin{aligned}
x_1&=-\frac{\ii\,r^6(L-h)^2}{2L^3(r+1)^2(r+L)^2}, & x_2&=-\frac{\ii\,L(L-h)^2}{2r^2(r+1)^2(r+L)^2},\\
x_3&=\frac{2\ii\,L^3(r+1)^6}{r^2(L-h)^2(r+L)^2}, & x_4&=\frac{2\ii\,(r+L)^6}{Lr^2(L-h)^2(r+1)^2},\\
Y&=\frac{2\ii}{\sqrt7}\,\frac{(L-1)Dh\,Q}{(L-h)P_0}. &&
\end{aligned}
\end{equation}
Here $L\ne h$, since $h=L$ would give $T=L$, whereas $T-L=2(L-1)^2\ne0$.

\begin{corollary}\label{cor:on-X}
With these definitions $x_1x_2x_3x_4=1$,
\[
1-\frac{u}{28}\Phi(x)=\frac{Q^2}{kP_0^2},\qquad\text{and}\qquad Y^2=(1-u^4)\Bigl(1-\frac u{28}\Phi(x)\Bigr).
\]
Thus $(u,x,Y)$ is a point of $X_{t_0}$.
\end{corollary}

\begin{proof}
Let $\psi=28/u=-28\ii L/h$ and $\ell=(\ell_1,\ell_2,\ell_3,\ell_4)=(r,1,r+1,r+L)$. Using $(L-h)^2=2LA$ one checks that $x_i=\psi w_i\ell_i^8/(kP_0^2)$ for $i=1,\dots,4$. Since $\ell_1\ell_2\ell_3\ell_4=P_0$ and $\psi^4=(28L/h)^4=k^4/(w_1w_2w_3w_4)$, the product of the $x_i$ equals $1$. As $u\psi=28$, Lemma~\ref{lem:key} gives $\frac u{28}\Phi(x)=\sum_iw_i\ell_i^8/(kP_0^2)=1-Q^2/(kP_0^2)$. Finally, by \eqref{eq:E-identities},
\[
(1-u^4)\frac{Q^2}{kP_0^2}=-\frac{4(L-1)^2D}{L^2}\cdot\frac{L^2Dh^2Q^2}{7(L-h)^2P_0^2}=Y^2 .
\]
\end{proof}

\begin{remark}\label{rem:plane-sections}
Lemma~\ref{lem:key} has the following geometric meaning. Let $s=u/28$, and consider the octic threefold $\widetilde Z$ of \S\ref{subsec:fibre-cohomology} with $\psi=1/s$. Choose $a\in\C^*$ and $\alpha_1,\dots,\alpha_4$ with $\alpha_i^8=a w_i$ and $(\alpha_1\alpha_2\alpha_3\alpha_4)^2=a k/\psi$; this is possible because $\psi^4=k^4/(w_1w_2w_3w_4)$. On the plane $\{(z_0:\alpha_1r:\alpha_2:\alpha_3(r+1):\alpha_4(r+L))\}$ the equation of $\widetilde Z$ becomes $z_0^8=a\,(kP_0^2-\sum_iw_i\ell_i^8)=a Q^2$. So the plane section splits into the two quartic curves $z_0^4=\pm\sqrt a\,Q(r)$, and their images in $Z_s$ are the two curves $v=\pm Q/(\sqrt kP_0)$ lying over the rational curve $r\mapsto x$ of \eqref{eq:parametrisation}. Thus this rational curve meets the branch surface $\{\Phi=1/s\}$ only at the four zeros of $Q$, each with even intersection multiplicity: it is totally tangent to the branch surface. Such splitting planes form a one-parameter family, parametrised by $E$, and the corresponding curves sweep out the surface $S$ constructed below.
\end{remark}

\subsection{The surface \texorpdfstring{$S$}{S}}\label{subsec:S}

Let $E^\circ\subset E$ be the complement of the points with $L\in\{0,1,\infty\}$ or $D=0$. For $e\in E^\circ$ we have $u(e)^4\ne1$ by \eqref{eq:E-identities}. Let $\Psi$ be the map from $\{(e,r): e\in E^\circ,\ r\in\C\setminus\{0,-1,-L\}\}$ to $X_{t_0}$ given by $u=u(e)$ and \eqref{eq:parametrisation}. Its image avoids $\Sing X_{t_0}$, which lies over $u^4=1$.

Let $S$ be the closure of the image of $\Psi$ in $X_{t_0}^\circ$. It is an irreducible algebraic surface, and $\Psi$ is birational onto $S$ by Corollary~\ref{cor:degree-one} below.

\begin{remark}\label{rem:degeneration}
As $e$ tends to one of the four points of $E$ with $D=0$ (where $u=\pm1$), the function $k$ tends to infinity while the $x_i$ stay bounded for $r$ away from $0,-1,-L,\infty$. Hence $1-t_0u\Phi(x)=Q^2/(kP_0^2)\to0$, and the curves degenerate into $\Sing X_{t_0}$. In particular $S$ is not closed in $X_{t_0}$: its closure meets $\Sing X_{t_0}$ over $u=\pm1$.
\end{remark}

\begin{lemma}\label{lem:symmetry}
The involution $\varsigma(L,h,r)=(1/L,\,h/L^2,\,1/r)$ preserves $E^\circ$ and the function $u$, and $\Psi\circ\varsigma=(12)\circ\iota\circ\Psi$, where $(12)$ exchanges $x_1$ and $x_2$.
\end{lemma}

\begin{proof}
One has $(h/L^2)^2=T/L^3=L^{-1}\,T(L^{-1})$, and $u$ is unchanged since $\ii(h/L^2)/L^{-1}=\ii h/L$. Under $\varsigma$ we get $L-h\mapsto(L-h)/L^2$, $r+1\mapsto(r+1)/r$, $r+L\mapsto(r+L)/(rL)$, $P_0\mapsto(r+1)(r+L)/(Lr^3)$ and $Q\mapsto L^2Q/r^4$. Substituting into \eqref{eq:parametrisation} gives $x_1\leftrightarrow x_2$, $x_3\mapsto x_3$, $x_4\mapsto x_4$ and $Y\mapsto-Y$.
\end{proof}

\subsection{The intersection number}\label{subsec:intersection}

\begin{proposition}\label{prop:intersection}
The surface $S$ and the cycle $\gamma$ of Lemma~\ref{lem:gamma} (for $t=t_0$) meet in exactly two points $p_+,p_-$, both lying over $u=\ii$. At each of them $S$ is smooth and the intersection is transverse with local intersection number $+1$. In particular $S\cdot\gamma=2$.
\end{proposition}

\begin{proof}
\emph{Step 1: points in the image of $\Psi$.} Suppose that $\Psi(e,r)\in\gamma$. Then $|x_j|=1$ for all $j$, and $u=u(e)$ lies in $[0,1)\cup\ii[0,1)$, since $\gamma$ lies over $[0,1]\cup\ii[0,1]$ and $u(e)^4\ne1$. Thus $L+L^{-1}=\frac{3-u^2}2$ is real and lies in $(1,2)$, so $|L|=1$ and $L\ne\pm1$. Write $L=e^{\ii\phi}$ with $0<|\phi|<\pi$, and $c=\cos(\phi/2)\in(0,1)$. Since $x_1/x_2=r^8/L^4$ and $x_3/x_4=L^4\bigl((r+1)/(r+L)\bigr)^8$, we get $|r|=1$ and $|r+1|=|r+L|$, so $r=\pm e^{\ii\phi/2}$, $|r+1|^2=2\pm2c$, and $|x_2|=1$ becomes $|L-h|^2=2|r+1|^4=8(1\pm c)^2$.

If $u=\varrho\in[0,1)$, then $h=-\ii uL=-\ii\varrho L$ and $|L-h|^2=1+\varrho^2$. From $2\cos\phi=\frac{3-\varrho^2}2$ we get $c^2=\frac{1+\cos\phi}2=\frac{7-\varrho^2}8$, so $1+\varrho^2=8(1-c^2)$. The condition becomes $(1\pm c)^2=(1-c)(1+c)$, which forces $c\in\{0,1\}$, contradicting $0<c<1$.

If $u=\ii\varrho$ with $\varrho\in[0,1)$, then $h=\varrho L$, $|L-h|^2=(1-\varrho)^2$ and $c^2=\frac{7+\varrho^2}8$. The sign $+$ is impossible because $8(1+c)^2>8>(1-\varrho)^2$. For the sign $-$ we get $c=1-\frac{1-\varrho}{2\sqrt2}$. Squaring and comparing with $c^2=\frac{7+\varrho^2}{8}=1-\frac{1-\varrho}4+\frac{(1-\varrho)^2}8$ gives $(1-\varrho)\bigl(\frac1{\sqrt2}-\frac14\bigr)=0$, i.e.\ $\varrho=1$, which is excluded.

Consequently the image of $\Psi$ does not meet $\gamma$.

\emph{Step 2: limit points.} Let $p\in S\cap\gamma$. Then $p=\lim\Psi(e_n,r_n)$ for a sequence in the domain of $\Psi$, and after passing to a subsequence $(e_n,r_n)\to(e_*,r_*)\in E\times\PP^1$. Since $u(e_n)\to u(p)$, which is finite, we have $L_*\notin\{0,\infty\}$. By Step~1, $(e_*,r_*)$ is not in the domain of $\Psi$, so one of the following holds.

(i) $e_*\in E^\circ$ and $r_*\in\{0,-1,-L_*,\infty\}$. These four points are distinct, and near each of them one coordinate $x_j$ has a zero of order $6$ and the other three have poles of order $2$, with coefficients that are bounded and bounded away from $0$ because $L-h\ne0$ near $e_*$. So some $|x_j(e_n,r_n)|$ tends to $0$ or $\infty$, contradicting $p\in\gamma$.

(ii) $D(e_*)=0$. The argument of (i) applies near $e_*$ (there $L\ne1$ and $L-h\ne0$) and excludes $r_*\in\{0,-1,-L_*,\infty\}$; so, as in Remark~\ref{rem:degeneration}, $p\in\Sing X_{t_0}$, which is impossible because $\gamma\subset X_{t_0}^\flat$ (Lemma~\ref{lem:gamma}(a)).

(iii) $L_*=1$. Then $u(p)^2=3-2(L_*+L_*^{-1})=-1$, so $u(p)=\ii$ (as $p\in\gamma$) and $h_*=1$. Put $L=1+\mu$. On the branch of $E$ with $h(0)=1$ we have $h=1+\mu+\mu^2-\frac{\mu^4}2+O(\mu^5)$, so $L-h=-\mu^2\bigl(1+O(\mu^2)\bigr)$. From $|x_1/x_2|\to1$ we get $|r_*|=1$, and from $|x_2|\to1$ and $|L-h|^2\sim|\mu|^4$ we get $|(r_n+1)(r_n+L_n)|\sim|\mu_n|^2/\sqrt2$, so $r_*=-1$. Writing $r_n=-1+b_n\mu_n$, so that $r_n+L_n=(b_n+1)\mu_n$, the conditions $|x_2|\to1$ and $|x_3/x_4|\to1$ become $|b_n(b_n+1)|\to2^{-1/2}$ and $|b_n|/|b_n+1|\to1$, so the $b_n$ stay in a compact subset of $\C\setminus\{0,-1\}$. Consider $\widehat\Psi(\mu,b)=\Psi\bigl(1+\mu,h(\mu),-1+b\mu\bigr)$. The negative powers of $\mu$ cancel in \eqref{eq:parametrisation}, so $\widehat\Psi$ extends holomorphically to a neighbourhood of $\{0\}\times(\C\setminus\{0,-1\})$, with
\[
\widehat\Psi(0,b)=\Bigl(\ii,\ -\frac{\ii}{2b^2(b+1)^2},\ -\frac{\ii}{2b^2(b+1)^2},\ \frac{2\ii b^6}{(b+1)^2},\ \frac{2\ii(b+1)^6}{b^2},\ 0\Bigr),
\]
in the coordinates $(u,x_1,x_2,x_3,x_4,Y)$. Passing to a further subsequence, we may assume $b_n\to b_*$; then $p=\widehat\Psi(0,b_*)$. The point $\widehat\Psi(0,b)$ lies over $\TR$ if and only if $2|b|^2|b+1|^2=1$, $2|b|^6=|b+1|^2$ and $2|b+1|^6=|b|^2$, that is, $|b|^2=|b+1|^2=2^{-1/2}$. So $b_*$ is one of $b_\pm=-\frac12\pm\ii c_0$, where $c_0=\frac12\sqrt{2\sqrt2-1}$. For $b=b_\pm$ we have $b(b+1)=-2^{-1/2}$ and $b+1=-\bar b$, so $x_1=x_2=-\ii$, $x_3=4\ii b^8$ and $x_4=4\ii\bar b^8$. Using $b_\pm^4=(1-\sqrt2)(1\mp\ii c_0)$ one finds $\Phi=-2\ii+8\ii\re(b^8)$ with $\re(b^8)=\frac{23-16\sqrt2}{4}$, hence
\begin{equation}\label{eq:v0}
1-t_0\,\ii\,\Phi=\frac{18-8\sqrt2}{7}=v_0^2,\qquad v_0=\frac{4-\sqrt2}{\sqrt7}>0 .
\end{equation}
The two points $p_\pm=\widehat\Psi(0,b_\pm)$ are distinct, since $x_3-x_4=-8\im(b^8)=\pm16c_0(3-2\sqrt2)$. They lie on $S$, as limits of $\widehat\Psi(\mu,b_\pm)$ for $\mu\to0$, and in $X_{t_0}^\circ$ because $1-t_0\ii\Phi\ne0$. Since $u(p_\pm)=\ii$, $Y=0$ and $x\in\TR$, they lie on $\gamma$.

\emph{Step 3: local coordinates.} Near $p_\pm$ we use $\xi_j=\log x_j$ ($j\le3$) and $y=Y/\sqrt{1-t_0u\Phi(x)}$, with the principal square root, which is holomorphic there by \eqref{eq:v0}. Then $y^2=1-u^4$, so $(y,\xi_1,\xi_2,\xi_3)$ are holomorphic coordinates near $p_\pm$. On $\gamma$ near $p_\pm$ we have $u=\ii\varrho$ with $\varrho\in[0,1]$, $x\in\TR$ and $y=\pm\sqrt{1-\varrho^4}$, where the sign is $+$ on $\Lambda_\ii^+$ and $-$ on $\Lambda_\ii^-$. Hence, near $p_\pm$, the support of $\gamma$ is $\{\im y=0,\ \re\xi_1=\re\xi_2=\re\xi_3=0\}$, and $\gamma=\Lambda_1-\Lambda_\ii$ coincides with $-\Lambda_\ii^++\Lambda_\ii^-$. On $\Lambda_\ii^+$ the parameter $\varrho$ increases while $y$ decreases, and on $\Lambda_\ii^-$ both increase. So $\gamma$ is oriented near $p_\pm$ by the ordered basis
$(\partial_{\re y},\partial_{\im\xi_1},\partial_{\im\xi_2},\partial_{\im\xi_3})$.

\emph{Step 4: transversality and orientation.} Expanding \eqref{eq:parametrisation} along $\widehat\Psi$ to first order in $\mu$ gives, with $m=b(b+1)$,
\begin{gather*}
\partial_\mu(\xi_1,\xi_2,\xi_3)\big|_{\mu=0}=\bigl(-3(2b+1),\ 2b+1,\ 2b+3\bigr),\\
\partial_b(\xi_1,\xi_2,\xi_3)\big|_{\mu=0}=\frac{2}{m}\bigl(-(2b+1),\ -(2b+1),\ 2b+3\bigr),\\
Y=\frac{\ii(2m^2+8m+1)}{\sqrt7\,m}\,\mu+O(\mu^2).
\end{gather*}
At $b=b_\pm$ we have $m=-2^{-1/2}$, so the coefficient of $\mu$ in $Y$ equals $2\ii v_0$ and $y=2\ii\mu+O(\mu^2)$. Write $b_\pm=-\frac12+\ii\tau$ with $\tau=\pm c_0$, so that $2b+1=2\ii\tau$. The derivatives of the functions $(\im y,\re\xi_1,\re\xi_2,\re\xi_3)$ with respect to $(\re\mu,\im\mu,\re b,\im b)$ at $(0,b_\pm)$ form the matrix
\[
\mathsf N=\begin{pmatrix}2&0&0&0\\0&6\tau&0&-4\sqrt2\tau\\0&-2\tau&0&-4\sqrt2\tau\\2&-2\tau&-4\sqrt2&4\sqrt2\tau\end{pmatrix},\qquad \det\mathsf N=-512\tau^2<0 .
\]
Therefore $\widehat\Psi$ is an immersion at $(0,b_\pm)$, and its image is transverse to $\gamma$. Consider the ordered basis
\[
(\partial_{\re y},\partial_{\im\xi_1},\partial_{\im\xi_2},\partial_{\im\xi_3},\partial_{\im y},\partial_{\re\xi_1},\partial_{\re\xi_2},\partial_{\re\xi_3}),
\]
consisting of an oriented basis of $T\gamma$ followed by the remaining coordinate vectors. It differs from the complex orientation $(\re y,\im y,\re\xi_1,\im\xi_1,\dots)$ by a permutation with nine inversions. In this basis the tangent vectors $\partial_{\re\mu},\partial_{\im\mu},\partial_{\re b},\partial_{\im b}$ of $S$, followed by those of $\gamma$, form the matrix $\left(\begin{smallmatrix}*&I_4\\\mathsf N&0\end{smallmatrix}\right)$, whose determinant is $\det\mathsf N<0$. Since $(\mu,b)$ are complex coordinates on $S$, this basis of $T_{p_\pm}S$ is positively oriented; the two signs cancel, so the local intersection number at $p_\pm$ is $+1$.

\emph{Step 5: multiplicity one.} By Step~2, every sequence in the domain of $\Psi$ whose image converges to $p_\pm$ eventually lies in the chart $(\mu,b)$ near $(0,b_\pm)$, where $\widehat\Psi$ is an injective immersion. Thus, near $p_\pm$, $S$ is the smooth surface $\widehat\Psi(\text{neighbourhood of }(0,b_\pm))$, and the local intersection numbers computed in Step~4 are those of $S$. Together with Steps~1 and~2, this proves $S\cdot\gamma=2$.
\end{proof}

\begin{corollary}\label{cor:degree-one}
The map $\Psi$ has degree one onto $S$: a general point of $S$ has exactly one preimage. In particular $\Psi$ is birational onto $S$.
\end{corollary}

\begin{proof}
By Step~5 of the proof of Proposition~\ref{prop:intersection}, every point of the image of $\Psi$ close to $p_+$, for instance $\widehat\Psi(\mu,b_+)$ with small $\mu\ne0$, has exactly one preimage. Since the number of preimages is constant on a dense Zariski-open subset of $S$, the claim follows.
\end{proof}

\section{The normal function and its Picard--Fuchs equation}\label{sec:normal-function}

\subsection{The curves in the fibres}\label{subsec:fibre-curves}

Let $E^{\circ\circ}\subset E^\circ$ be the complement of the points where $h=0$, $L=-1$ or $u^4=7^4$, or where $Q$ has a multiple root. These are finitely many points, since the discriminant of $Q$ is a nonzero rational function on $E$, as one checks at a single point. The roots of $Q$ lie in $\C\setminus\{0,-1,-L\}$, since $Q$ has degree $4$, $Q(0)=1$, $Q(-1)=A/L^2$, $Q(-L)=A$, and $A=(L-h)^2/(2L)\ne0$ on $E^\circ$. By the proof of Lemma~\ref{lem:symmetry}, the roots of $Q$ at $\varsigma(e)$ are the inverses of those at $e$, so $E^{\circ\circ}$ is stable under $\varsigma$. For $e\in E^{\circ\circ}$ put $s(e)=t_0u(e)=u(e)/28$; then $s(e)\in\mathcal P$. The function $k$ has no zeros or poles on $E^{\circ\circ}$; fix a square root $\sqrt{k}$ of $k(e)$. By Corollary~\ref{cor:on-X},
\begin{equation}\label{eq:varphi}
1-s(e)\,\Phi\bigl(x(e,r)\bigr)=\varphi_e(r)^2,\qquad \varphi_e(r)=\frac{Q(r)}{\sqrt k\,P_0(r)} .
\end{equation}
So the preimage in $Z_{s(e)}$ of the rational curve $r\mapsto x(e,r)$ is the union of the two curves $C_e^\pm=\{(x(e,r),\pm\varphi_e(r)) : r\in\C\setminus\{0,-1,-L\}\}$, which intersect in the four points over the roots of $Q$, the \emph{points of tangency}. The four points $r\in\{0,-1,-L,\infty\}$, where the curve leaves the torus, are its \emph{punctures}. The curves $C_e^\pm$ are closed in $Z_{s(e)}$, since $x(e,r)$ leaves every compact subset of $\TT$ as $r$ tends to a puncture. By Remark~\ref{rem:plane-sections}, their closures $\overline C{}^\pm_e$ in $\overline Z_{s(e)}$ are the images of the two quartic curves $z_0^4=\pm\sqrt a\,Q(r)$ in a plane section of $\widetilde Z$; in particular they are compact. At the punctures $z_0\ne0$, because $Q$ has degree $4$ and no roots in $\{0,-1,-L\}$. Hence $\overline C{}^\pm_e\setminus C^\pm_e$ consists of four points of $\overline U_{s(e)}\setminus U_{s(e)}$, and $\overline C{}^\pm_e$ meets $\overline R_{s(e)}$ only at the points of tangency.

With $u=u(e)$ we choose the square root $\delta$ of $1-u^4$ determined by
\begin{equation}\label{eq:delta-convention}
\frac{\delta}{\sqrt k}=\frac{2\ii(L-1)Dh}{\sqrt7\,(L-h)};
\end{equation}
this defines a square root of $1-u^4$, because the square of the right-hand side is $(1-u^4)/k=-\frac{4(L-1)^2D^2h^2}{7(L-h)^2}$ by \eqref{eq:E-identities}. Then $Y(e,r)=\delta\varphi_e(r)$, so under the identification \eqref{eq:fibre-identification} the curve $\Psi(e,\cdot)$ corresponds to $C_e^+$.

\begin{lemma}\label{lem:two-branches}
Let $e\in E^{\circ\circ}$ and $u=u(e)$. Then $\Psi$ is proper over a neighbourhood of $u$. Identify $\mathrm{pr}^{-1}(u)$ with $Z_{s(e)}$ by \eqref{eq:fibre-identification}, with $\delta$ as in \eqref{eq:delta-convention}. Then the fibre of $S$ over $u$ is the cycle $C_e^++(12)_*C_e^-$, and $e_{\chi_0}[C_e^++(12)_*C_e^-]=e_{\chi_0}[C_e^+-C_e^-]$.
\end{lemma}

\begin{proof}
The points of $E$ over $u$ are $e$ and $\varsigma(e)$, because $u$ determines $L$ up to $L\mapsto L^{-1}$ by \eqref{eq:E-identities}, and then $h=-\ii uL$; both lie in $E^{\circ\circ}$. A point of $S$ over $u$ is a limit of points $\Psi(e_n,r_n)$ with $u(e_n)\to u$. After passing to a subsequence, $e_n$ tends to $e$ or to $\varsigma(e)$, and $r_n$ cannot tend to a puncture, since the limit would then not lie in $\C\times\TT\times\C$ (see Step~2(i) of the proof of Proposition~\ref{prop:intersection}). Hence the fibre of $S$ over $u$ is the union of the images of $\Psi(e,\cdot)$ and $\Psi(\varsigma(e),\cdot)$. By Lemma~\ref{lem:symmetry}, $\Psi(\varsigma(e),\cdot)=(12)\iota\Psi(e,\cdot)$, which corresponds to $(12)_*\iota_*C_e^+=(12)_*C_e^-$. The same argument shows that $\Psi$ is proper over a neighbourhood of $u$. As $\Psi$ has degree one (Corollary~\ref{cor:degree-one}), the projection formula shows that the fibre of $S$ over $u$, as a cycle, is the push-forward under $\Psi$ of the fibre of $(e',r)\mapsto u(e')$ over $u$. That fibre is the reduced curve $(\{e\}\cup\{\varsigma(e)\})\times\PP^1$, with the punctures removed, because $u\colon E\to\PP^1$ is unramified at $e$ and $\varsigma(e)$ (its ramification points are the four points with $L=\pm1$). Moreover $r\mapsto\Psi(e,r)$ is generically injective, since $x_1/x_2=r^8/L^4$ determines $r$ up to an eighth root of unity and $x_2$ then determines it for general $r$; so both curves occur in the fibre with multiplicity one. Finally $e_{\chi_0}(12)_*=\sgn(12)\,e_{\chi_0}=-e_{\chi_0}$, so $e_{\chi_0}[(12)_*C_e^-]=-e_{\chi_0}[C_e^-]$.
\end{proof}

\subsection{The cycles \texorpdfstring{$\Sigma_s$}{Sigma\_s}}\label{subsec:Sigma}

Fix $e_\ast\in E^{\circ\circ}$ and a small disc $W$ around $u(e_\ast)$ such that $u^{-1}(W)$ contains a disc $D_\ast\subset E^{\circ\circ}$ around $e_\ast$ which is mapped isomorphically onto $W$, and choose a holomorphic branch of $\sqrt k$ on $D_\ast$. For $u\in W$ let $e=e(u)$ be the corresponding point of $D_\ast$, and put $s=u/28=s(e)$. Let $\mathcal M\subset\TT$ be the surface swept out by the curves $r\mapsto x(e',r)$, $e'\in D_\ast$; it does not depend on $s$. Let $\mathcal M_s$ be the closure in $\overline U_s$ of the preimage of $\mathcal M$ in $U_s$. By \eqref{eq:varphi},
\begin{equation}\label{eq:sPhi-on-M}
s\,\Phi\bigl(x(e',r)\bigr)=\frac{s}{s(e')}\bigl(1-\varphi_{e'}(r)^2\bigr).
\end{equation}

At the points of tangency we join $C_e^+$ and $C_e^-$ by cylinders, as follows. Let $r_p$ be a root of $Q$ (for $e$). Differentiating \eqref{eq:sPhi-on-M} with respect to $u'=u(e')$ at $e'=e$, $r=r_p$ gives $\partial_{u'}\bigl(s\Phi(x(e',r))\bigr)=-1/u\ne0$. By the implicit function theorem, near $(r_p,e)$ the equation $v^2=1-s\Phi(x(e',r))$ determines $u'$ as a holomorphic function of $(r,v^2)$, so $(r,v)$ are local coordinates on the part of the preimage of $\mathcal M$ in $Z_s$ swept out by the curves with $(e',r)$ near $(e,r_p)$. Here we use that $(r,u')\mapsto x(e',r)$ is an immersion at $(r_p,u)$: $\partial_rx\ne0$, as the $\partial_r\log x_i$ have no common zero for $L\ne0,1$, and $\partial_rx$ is tangent to the level set of $s\Phi$ at $r_p$, since $\partial_r(s\Phi(x(e,r)))=-\partial_r(\varphi_e^2)$ vanishes there, whereas $\partial_{u'}x$ is not. For small $\epsilon>0$ let $\mathcal C_p$ be the cylinder consisting of the points with $|r-r_p|=\epsilon$ and $v=\zeta\varphi_e(r)$, $\zeta$ running along the upper half of the unit circle from $-1$ to $1$. It lies in $\mathcal M_s$ and joins $C_e^-$ to $C_e^+$; we orient it by the anticlockwise circle followed by the direction of $\zeta$.

Let $\overline C{}^\pm_{e,\epsilon}$ be the curves $\overline C{}^\pm_e$ with the discs $|r-r_p|<\epsilon$ around the four points of tangency removed. Then
\[
\Sigma_s=\overline C{}^+_{e,\epsilon}-\overline C{}^-_{e,\epsilon}-\sum_{Q(r_p)=0}\mathcal C_p
\]
is a closed $2$-cycle in $\overline U_s$: near $r_p$ the boundary of $\overline C{}^+_{e,\epsilon}-\overline C{}^-_{e,\epsilon}$ is the anticlockwise circle on $C_e^-$ minus that on $C_e^+$, and so is $\partial\mathcal C_p$.

\begin{lemma}\label{lem:Sigma}
\begin{enumerate}
\item[(a)] $e_{\chi_0}\Sigma_s$ is the boundary of a rational $3$-chain $\Gamma_s$ in $\overline U_s$.
\item[(b)] Regard $\overline C{}^\pm_e\cap\overline U_s$, the curves without the points of tangency, as locally finite $2$-cycles in $\overline U_s$. For each $r_p$ let $K_p\subset\mathcal M_s$ be the set of points with coordinates $(r,\zeta\varphi_e(r))$, where $0<|r-r_p|\le\epsilon$ and $\zeta$ lies on the upper half of the unit circle. With a suitable orientation, $K=\sum_pK_p$ is a locally finite $3$-chain in $\overline U_s$ with $\partial K=(\overline C{}^+_e-\overline C{}^-_e)-\Sigma_s$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The cycle $e_{\chi_0}\Sigma_s$ is $\iota$-anti-invariant, and $H_2(\overline U_s,\Q)^-=0$ by Proposition~\ref{prop:fibre-cohomology} and the universal coefficient theorem.

(b) Near $r_p$, the cycle $(\overline C{}^+_e-\overline C{}^-_e)-\Sigma_s$ is $D^+_p-D^-_p+\mathcal C_p$, where $D^\pm_p$ is the set of points with coordinates $(r,\pm\varphi_e(r))$, $0<|r-r_p|<\epsilon$. The set $K_p$ is swept out by the half-circles joining $D^-_p$ to $D^+_p$, so its boundary is $\pm(D^+_p-D^-_p+\mathcal C_p)$; there is no boundary at $r=r_p$, since this end tends to $\overline R_s$, which is not in $\overline U_s$.
\end{proof}

\subsection{The inhomogeneous Picard--Fuchs equation}\label{subsec:inhomogeneous}

By Lemma~\ref{lem:Sigma}(a) we can choose rational $3$-chains $\Gamma_s$ in $\overline U_s$ with $\partial\Gamma_s=e_{\chi_0}\Sigma_s$, depending piecewise smoothly on $u\in W$: choose $\Gamma_{s_1}$ for one $s_1$, transport it along a trivialisation of the family $\{\overline U_s\}$, and add the chain swept out by a homotopy from the transported cycle to $e_{\chi_0}\Sigma_s$. For $j\ge0$ put $\nu_j(u)=(2\pi\ii)^{-3}\int_{\Gamma_s}\vartheta^j\eta_s$, where $s=u/28$; on functions of $u$ we have $\vartheta=s\,\partial_s=u\,\partial_u$.

\begin{proposition}\label{prop:inhomogeneous}
\begin{enumerate}
\item[(a)] $\vartheta\nu_j=\nu_{j+1}$ for all $j\ge0$.
\item[(b)] $\Lop\nu_0=-(2\pi\ii)^{-3}\sum_{Q(r_p)=0}\int_{\mathcal C_p}\beta_s$.
\end{enumerate}
\end{proposition}

\begin{proof}
We trivialise the family $\{\overline U_s\}$ locally, keeping the torus coordinates $x$ fixed on $U_s$ (near $\overline U_s\setminus U_s$ this amounts to keeping $z_1,z_2,z_3$ fixed in the chart $z_4=1$ of \S\ref{subsec:fibre-cohomology}); then $\partial_s$ acts on forms as in \S\ref{subsec:PF}. If the chains $\Gamma_s$ are moved by a vector field whose component tangent to the fibres is $\mathcal V$, then for any family of closed $3$-forms $\omega_s$
\[
\partial_s\int_{\Gamma_s}\omega_s=\int_{\Gamma_s}\partial_s\omega_s+\int_{\partial\Gamma_s}\mathcal V\lrcorner\,\omega_s .
\]
In these coordinates the boundary $\partial\Gamma_s=e_{\chi_0}\Sigma_s$ moves inside the fixed complex surfaces $\sigma(\mathcal M_s)$, $\sigma\in\Sy$, so $\mathcal V$ can be chosen tangent to them along $\partial\Gamma_s$. The forms $\vartheta^j\eta_s$ are of type $(3,0)$, and a $(3,0)$-form vanishes on any three vectors lying in a complex subspace of dimension $2$. Hence $\mathcal V\lrcorner\,\vartheta^j\eta_s$ vanishes on $\partial\Gamma_s$, and we obtain $\vartheta\nu_j=\nu_{j+1}$ for all $j\ge0$. This proves (a). By Proposition~\ref{prop:PF} and Stokes' theorem, it follows that
\[
\Lop\nu_0=\frac1{(2\pi\ii)^3}\int_{\Gamma_s}\dd\beta_s=\frac1{(2\pi\ii)^3}\int_{e_{\chi_0}\Sigma_s}\beta_s=\frac1{(2\pi\ii)^3}\int_{\Sigma_s}\beta_s ,
\]
where the last step uses $e_{\chi_0}\beta_s=\beta_s$ (Proposition~\ref{prop:PF}). Since $\beta_s$ is holomorphic on $\overline U_s$, it restricts to zero on the complex curves $\overline C{}^\pm_{e,\epsilon}$, including near the punctures, so only the cylinders $\mathcal C_p$ contribute to $\int_{\Sigma_s}\beta_s$. This proves (b).
\end{proof}

\subsection{The contribution of a point of tangency}\label{subsec:residue}

Near the points of tangency we use $(r,u')$, $u'=u(e')$, as coordinates on $\mathcal M$ and write the restriction of $\beta_s$ to $\mathcal M_s$ as $\beta_s=b(r,u')\,v^{-7}\,\dd r\wedge\dd u'$. Explicitly, $b=\frac18(N_1m_1-N_2m_2+N_3m_3)$, where $m_i$ is the $2\times2$ minor obtained by deleting the $i$th column of the matrix $\left(\begin{smallmatrix}\partial_r\log x_1&\partial_r\log x_2&\partial_r\log x_3\\ \partial_{u'}\log x_1&\partial_{u'}\log x_2&\partial_{u'}\log x_3\end{smallmatrix}\right)$. Let $\Delta(r,u')=\partial_{u'}\bigl(s\Phi(x(e',r))\bigr)$, the derivative being taken at fixed $r$ and $s$, and put
\begin{equation}\label{eq:j-coefficients}
j_0=-\frac{2b}{\Delta},\qquad j_1=-\frac{\partial_{u'}j_0}{\Delta},\qquad j_2=\frac{(\partial_{u'}^2j_0)\Delta-(\partial_{u'}j_0)(\partial_{u'}\Delta)}{2\Delta^3},
\end{equation}
all evaluated at $u'=u$, so that they become meromorphic functions of $r$. Let
\[
\mathcal H_e=-\frac{2j_0}{5\varphi_e^5}-\frac{4j_1}{15\varphi_e^3}-\frac{16j_2}{15\varphi_e}.
\]

\begin{lemma}\label{lem:tangency}
For every root $r_p$ of $Q$ we have $\int_{\mathcal C_p}\beta_s=2\pi\ii\,\Res_{r=r_p}\mathcal H_e\,\dd r$.
\end{lemma}

\begin{proof}
On $\mathcal M_s$ we have $v^2=1-s\Phi(x(e',r))$, hence $2v\,\dd v=-\Delta\,\dd u'$ at fixed $r$, and $\dd r\wedge\dd u'=-(2v/\Delta)\,\dd r\wedge\dd v$. Therefore
$\beta_s=J(r,v^2)\,v^{-6}\,\dd r\wedge\dd v$, where $J(r,v^2)=-2b/\Delta$ is evaluated at the point $u'=u'(r,v^2)$ of \S\ref{subsec:Sigma}. At fixed $r$ we have $\partial_{v^2}=-\Delta^{-1}\partial_{u'}$, and $v^2=\varphi_e(r)^2$ corresponds to $u'=u$. By Taylor's formula, $J(r,v^2)=\sum_{n\ge0}j_n(r)(v^2-\varphi_e^2)^n$, with $j_0,j_1,j_2$ as in \eqref{eq:j-coefficients} and all $j_n$ holomorphic near $r_p$; the series converges on $\mathcal C_p$ for small $\epsilon$, because there $|v^2-\varphi_e^2|\le2|\varphi_e|^2$ and $\varphi_e=O(\epsilon)$. Each term $(v^2-\varphi_e^2)^nv^{-6}$ is a Laurent polynomial in $v$ with only even powers, so its integral from $-\varphi_e$ to $\varphi_e$ does not depend on the path, and
\[
\int_{-\varphi_e}^{\varphi_e}\frac{(v^2-\varphi_e^2)^n}{v^6}\,\dd v=-\frac{2}{5\varphi_e^5},\ -\frac{4}{15\varphi_e^3},\ -\frac{16}{15\varphi_e}\qquad(n=0,1,2),
\]
while for $n\ge3$ the result is a constant times $\varphi_e^{2n-5}$, which is holomorphic at $r_p$. Integrating over the circle $|r-r_p|=\epsilon$ gives the claim.
\end{proof}

\begin{proposition}\label{prop:residue-formula}
For $u\in W$,
\[
\Lop\nu_0(u)=\frac1{4\pi^2}\sum_{Q(r_p)=0}\Res_{r=r_p}\mathcal H_e\,\dd r .
\]
\end{proposition}

\begin{proof}
Combine Proposition~\ref{prop:inhomogeneous}(b) with Lemma~\ref{lem:tangency}, using $-2\pi\ii/(2\pi\ii)^3=1/(4\pi^2)$.
\end{proof}

\subsection{Evaluation of the residues}\label{subsec:evaluation}

Put $\mathcal R=(\sqrt k)^{-1}\sum_{Q(r_p)=0}\Res_{r=r_p}\mathcal H_e\,\dd r$. Since $j_0,j_1,j_2$ do not involve $\sqrt k$, while $\varphi_e$ occurs in $\mathcal H_e$ only with the odd exponents $-5,-3,-1$ and $\varphi_e^{-m}$ is $k^{m/2}$ times a rational function of $r$, $\mathcal R$ does not depend on the choice of $\sqrt k$. As a symmetric function of the roots of $Q$, it lies in the function field $\C(E)=\C(L,h)$.

\begin{proposition}\label{prop:source}
We have
\begin{equation}\label{eq:residue-identity}
\frac{(L-h)\,\mathcal R}{(L-1)Dh}=\frac{32u^2\,(3u^{10}-105u^8-1614u^6-7574u^4-2709u^2-2401)}{343\,(u^4-1)^3}.
\end{equation}
Consequently, with $\delta$ as in \eqref{eq:delta-convention},
\begin{equation}\label{eq:source}
\delta\,\pi^2\,\Lop\nu_0(u)=\ii\sqrt7\,r_0(u),
\end{equation}
where
\[
r_0(u)=\frac{4u^2\,(3u^{10}-105u^8-1614u^6-7574u^4-2709u^2-2401)}{343\,(u^4-1)^2}.
\]
\end{proposition}

\begin{proof}
Both sides of \eqref{eq:residue-identity} are explicit elements of $\C(E)$, and we verified the identity by a finite computation in exact arithmetic, described in Appendix~\ref{app:computation}. For \eqref{eq:source}, we have $\Lop\nu_0=\sqrt k\,\mathcal R/(4\pi^2)$ by Proposition~\ref{prop:residue-formula}. By \eqref{eq:delta-convention},
\[
\delta\sqrt k=\frac{\delta^2}{\delta/\sqrt k}=-\frac{\ii\sqrt7\,(1-u^4)(L-h)}{2(L-1)Dh},
\]
so $\delta\pi^2\Lop\nu_0=\frac14\delta\sqrt k\,\mathcal R=-\frac{\ii\sqrt7}{8}(1-u^4)\frac{(L-h)\mathcal R}{(L-1)Dh}$, and \eqref{eq:source} follows from \eqref{eq:residue-identity}.
\end{proof}

\section{The class of \texorpdfstring{$S$}{S}}\label{sec:class}

\subsection{Set-up}\label{subsec:class-setup}

Let $B=\{u\in\C: |u|<2\}$ and $X_B=\mathrm{pr}^{-1}(B)\cap X^\flat_{t_0}$.
For $u\in B$ with $u\ne0$ and $u^4\ne1$ we have $0<|t_0u|<1/4$, so $t_0u\in\mathcal P$ and the fibre of $X_B$ over $u$ is identified with $U_{t_0u}$ by \eqref{eq:fibre-identification}. The cycle $\gamma$ of Lemma~\ref{lem:gamma} (for $t=t_0$) lies in $X_B$. As $S$ is closed in $X_{t_0}^\circ$, the surface $S\cap X_B$ is closed in $X_B$; we write $\PD(S)\in H^4(X_B,\Q)$ for its Poincar\'e dual.

Let $\mathcal Z\subset B$ be a finite set, stable under $u\mapsto\ii u$, containing $0$, the fourth roots of unity, and all points $u(e)\in B$ with $e\in E\setminus E^{\circ\circ}$. Let $B^\circ=B\setminus\mathcal Z$ and $X_{B^\circ}=\mathrm{pr}^{-1}(B^\circ)\cap X_B$. Both $X_B$ and $X_{B^\circ}$ are stable under $G$.

\begin{lemma}\label{lem:injective}
The restriction map $H^4(X_B,\C)^{\chi_0}\to H^4(X_{B^\circ},\C)^{\chi_0}$ is injective.
\end{lemma}

\begin{proof}
For $z\in\mathcal Z$ let $\mathcal F_z$ be the reduced fibre of $X_B$ over $z$. These are smooth divisors:
\begin{itemize}
\item for $z^4=1$, $\mathcal F_z=\{u=z,\ Y=0\}\cong\TT\setminus\{\Phi=1/(t_0z)\}$, and $u-z$ is a unit times $Y^2$ near $\mathcal F_z$;
\item $\mathcal F_0=\{u=0,\ Y=\pm1\}$ is the disjoint union of two copies of $\TT$;
\item for the other $z$, $\mathcal F_z\cong U_{t_0z}$.
\end{itemize}
Since the $\mathcal F_z$ are disjoint, the Gysin sequence for $X_{B^\circ}=X_B\setminus\bigcup_z\mathcal F_z$ shows that the kernel of the restriction map in degree $4$ is the image of $\bigoplus_zH^2(\mathcal F_z,\C)$. The Gysin maps are compatible with $\Sy\times\langle\iota\rangle$, which acts holomorphically, so it suffices to show $H^2(\mathcal F_z,\C)^{\chi_0}=0$. For $z^4=1$ this holds because $\iota$ acts trivially on $\mathcal F_z$. For $z=0$ the involution $\iota$ exchanges the two tori, so $H^2(\mathcal F_0)^-\cong H^2(\TT)$ as a representation of $\Sy$. Here $H^1(\TT)$ is the standard representation $\mathrm{St}$ of $\Sy$, so $H^2(\TT)=\Lambda^2\mathrm{St}\cong\mathrm{St}\otimes\sgn$ contains no copy of $\sgn$. For the remaining $z$ we use $H^2(U_{t_0z})^-=0$ (Proposition~\ref{prop:fibre-cohomology}).
\end{proof}

\subsection{Cohomology classes on \texorpdfstring{$X_{B^\circ}$}{X\_B\textdegree}}\label{subsec:classes}

By Proposition~\ref{prop:fibre-cohomology}(c), the map $\mathrm{pr}\colon X_{B^\circ}\to B^\circ$ is a locally trivial fibration; its fibre over $u$ is identified with $U_{t_0u}$ by \eqref{eq:fibre-identification}, for either choice of $\delta$. The two identifications differ by $\iota$, which extends to $\overline U_s$; hence the partial compactifications $\overline U_{t_0u}$, $u\in B^\circ$, glue to a locally trivial family $\overline X_{B^\circ}\to B^\circ$ that contains $X_{B^\circ}$ as an open subset. For the fibres of both families the $\chi_0$-part of the cohomology vanishes outside degree $3$ by Proposition~\ref{prop:fibre-cohomology}(a),(b); in degree $3$ it is the $\iota$-anti-invariant part, on which $\Sy$ acts by $\sgn$ (Lemma~\ref{lem:monodromy}(c)). Since $B^\circ$ is homotopy equivalent to a graph, in total degree $4$ the $\chi_0$-part of the Leray spectral sequence of either family consists of the single term $E_2^{1,3}=H^1(B^\circ,R^3\mathrm{pr}_*\C)^{\chi_0}$; in particular $H^4(\overline X_{B^\circ},\C)^{\chi_0}\cong E_2^{1,3}$.

We represent classes on $X_{B^\circ}$ by differential forms, using the coordinates $(u,x)$ and the forms $\eta=\eta_{t_0u}$ on the fibres. Let $f$ be holomorphic on $B^\circ$ and $j\ge0$. Since $\vartheta^j\eta/\delta$ is $\delta^{2j}/Y^{2j+1}$ times a polynomial in $t_0u\Phi$, times $\omega_0$, the $4$-form $\frac{\dd u}{u}\wedge\frac{f(u)}{\delta}\,\vartheta^j\eta$ on $X_{B^\circ}$ does not depend on the choice of $\delta$. It is holomorphic of top degree, hence closed, and it extends holomorphically to $\overline X_{B^\circ}$ by Proposition~\ref{prop:PF}. As $\eta/\delta=\omega_0/Y$ and $\rho^*$ fixes $\dd u/u$, $\omega_0$ and $Y$, we have
\begin{equation}\label{eq:rho-on-forms}
\rho^*\Bigl(\frac{\dd u}{u}\wedge\frac{f(u)}{\delta}\eta\Bigr)=\frac{\dd u}{u}\wedge\frac{f(\ii u)}{\delta}\eta .
\end{equation}

\begin{lemma}\label{lem:reduction}
For $f$ holomorphic on $B^\circ$ let $\vartheta^\dagger f=-\delta\,\vartheta(f/\delta)=-\vartheta f-\frac{2u^4}{1-u^4}f$, where $\vartheta=u\,\dd/\dd u$.
\begin{enumerate}
\item[(a)] For $j\ge1$ the forms $\frac{\dd u}{u}\wedge\frac f\delta\vartheta^j\eta$ and $\frac{\dd u}{u}\wedge\frac{\vartheta^\dagger f}{\delta}\vartheta^{j-1}\eta$ differ by an exact form on $X_{B^\circ}$.
\item[(b)] On $X_{B^\circ}$ the class of $\theta^j\Omega_{t_0}$ is represented by $\frac{\dd u}u\wedge\frac{b_j}\delta\eta$ with $b_j=4^{-j}(\vartheta^\dagger)^j(u^2)$. In particular $[P(\theta)\Omega_{t_0}]$ is represented by $\frac{\dd u}u\wedge\frac{b_P}\delta\eta$, where
\[
b_P=15b_0+304b_1+1920b_2=\frac{u^2\,(343+1082u^4+15u^8)}{(1-u^4)^2}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The $3$-form $\frac f\delta\vartheta^{j-1}\eta$ is well defined on $X_{B^\circ}$, and since $u\,\partial_u$ acts on $\eta$ as $\vartheta$,
\[
\dd\Bigl(\frac f\delta\,\vartheta^{j-1}\eta\Bigr)=\frac{\dd u}{u}\wedge\Bigl(\vartheta\Bigl(\frac f\delta\Bigr)\vartheta^{j-1}\eta+\frac f\delta\,\vartheta^j\eta\Bigr).
\]
(b) By \eqref{eq:Omega-fibred}, $\theta^j\Omega_{t_0}=\frac{\dd u}{u}\wedge\frac{u^2}{\delta}4^{-j}\vartheta^j\eta$, because $\theta=\frac t4\partial_t$ and $t\partial_t$ acts on $\eta_{tu}$ as $\vartheta$. The claim follows by applying (a) $j$ times. For the formula for $b_P$, we have $b_1=\frac14\vartheta^\dagger(u^2)=-\frac{u^2}{2(1-u^4)}$ and $b_2=\frac14\vartheta^\dagger(b_1)=\frac{u^2(1+2u^4)}{4(1-u^4)^2}$.
\end{proof}

\subsection{The class of \texorpdfstring{$S$ on $X_{B^\circ}$}{S on X\_B\textdegree}}\label{subsec:class-on-open}

\begin{proposition}\label{prop:class-open}
In $H^4(X_{B^\circ},\C)$,
\[
(2\pi\ii)^2\,e_{\chi_0}\PD(S)=\Bigl[\frac{\dd u}{u}\wedge\frac{\ii\sqrt7\,r_0(u)}{32\,\delta}\,\eta_{t_0u}\Bigr],
\]
with $r_0$ as in Proposition~\ref{prop:source}.
\end{proposition}

\begin{proof}
Let $\overline S$ be the closure of $S\cap X_{B^\circ}$ in $\overline X_{B^\circ}$. Since $\PD(\overline S)$ restricts to $\PD(S)$ on $X_{B^\circ}$ and the form on the right-hand side extends to $\overline X_{B^\circ}$, it suffices to prove the identity on $\overline X_{B^\circ}$ with $\overline S$ in place of $S$. We use currents of integration: for a locally finite chain $G$ in $\overline X_{B^\circ}$ let $[G]$ be the current with $\int\xi\wedge[G]=\int_G\xi$ for compactly supported forms $\xi$ of degree $\dim G$. For a closed cycle $Z$ the current $[Z]$ represents $\PD(Z)$, and Stokes' theorem gives $[\partial G]=-\dd[G]$ if $\dim G$ is odd.

\emph{Local chains.} Cover $B^\circ$ by convex discs $W_\alpha$ as in \S\ref{subsec:Sigma}. Over $W_\alpha$ choose $\Sigma^\alpha_s$ and $K^\alpha_s$ as in \S\ref{subsec:Sigma}, and $\Gamma^\alpha_s$ and $\nu^\alpha_j$ as in \S\ref{subsec:inhomogeneous}. Replacing $\Gamma^\alpha_s$ by $e_{\chi_0}\Gamma^\alpha_s$, which does not change the $\nu^\alpha_j$, we may assume that $\Gamma^\alpha_s$ is $\chi_0$-isotypic. Put $G^\alpha_s=\Gamma^\alpha_s+e_{\chi_0}K^\alpha_s$.
By Lemma~\ref{lem:Sigma}(b), $\partial G^\alpha_s=e_{\chi_0}(\overline C{}^+_e-\overline C{}^-_e)$, which by Lemma~\ref{lem:two-branches} is the image under $e_{\chi_0}$ of the fibre of $\overline S$ over $u$. Since $\Psi$ is proper of degree one over $W_\alpha$ (by the same lemma), these fibres make up $\overline S\cap\mathrm{pr}^{-1}(W_\alpha)$. Let $G^\alpha$ be the $5$-chain swept out by the chains $G^\alpha_s$, $u\in W_\alpha$, oriented by the base followed by the fibre; since the base has even dimension, $\partial G^\alpha$ is swept out by the $\partial G^\alpha_s$ with the same convention. Hence $\partial G^\alpha=e_{\chi_0}\overline S$ in $\mathrm{pr}^{-1}(W_\alpha)$, and
\begin{equation}\label{eq:local-cycle}
e_{\chi_0}[\overline S]=-\dd[G^\alpha]\qquad\text{on }\mathrm{pr}^{-1}(W_\alpha).
\end{equation}
Over $W_\alpha\cap W_{\alpha'}$ the two constructions may use different radii $\epsilon$ and different points $e$, $\varsigma(e)$ of $E$ over $u$. By Lemma~\ref{lem:symmetry}, the chains built from $\varsigma(e)$ are the images under $(12)\iota$ of those built from $e$ with the circles $|r-r_p|=\epsilon$ replaced by the closed curves $|r^{-1}-r_p^{-1}|=\epsilon$, and $e_{\chi_0}(12)_*\iota_*=e_{\chi_0}$. Therefore $e_{\chi_0}K^\alpha_s$ and $e_{\chi_0}K^{\alpha'}_s$ coincide near the points of tangency, and their difference is a compact $3$-chain contained in the surfaces $\sigma(\mathcal M_s)$, $\sigma\in\Sy$, on which the forms $\vartheta^j\eta$ vanish. Consequently $c_{\alpha\alpha'}=G^\alpha_s-G^{\alpha'}_s$ is a continuous family of compact $3$-cycles in $\overline U_{t_0u}$, which are $\chi_0$-isotypic since $G^\alpha_s$ and $G^{\alpha'}_s$ are. These chains depend on $\sqrt k$ and $\delta$ only through $\delta/\sqrt k$, whereas replacing $(\sqrt k,\delta)$ by $(-\sqrt k,-\delta)$ changes the signs of $\eta$, $\beta_{t_0u}$ and the $\nu^\alpha_j$. Computing $\eta$ and the $\nu^{\alpha'}_j$ with the same $\delta$ as over $W_\alpha$, we have $\int_{c_{\alpha\alpha'}}\vartheta^j\eta=(2\pi\ii)^3(\nu^\alpha_j-\nu^{\alpha'}_j)$.

\emph{Local primitives.} On $\mathrm{pr}^{-1}(W_\alpha)$ we identify the fibres with $\overline U_{t_0u}$ by \eqref{eq:fibre-identification}, with $\delta$ as in \eqref{eq:delta-convention}, and regard $\bfE=(\eta,\vartheta\eta,\vartheta^2\eta,\vartheta^3\eta)^{\mathsf T}$ as a vector of $3$-forms on $\mathrm{pr}^{-1}(W_\alpha)$ that involve only the fibre coordinates. Put $\boldsymbol\nu^\alpha=(\nu^\alpha_0,\dots,\nu^\alpha_3)^{\mathsf T}$ and
\[
\tilde a_\alpha=-\frac{(2\pi\ii)^3}{\kappa}\,(\boldsymbol\nu^\alpha)^{\mathsf T}\sfB\,\bfE=-\frac1{128}(\boldsymbol\nu^\alpha)^{\mathsf T}\sfB\,\bfE ,\qquad
\mu_\alpha=\frac{\nu^\alpha_0}{128}\,\frac{\dd u}{u}\wedge\beta_{t_0u}.
\]
These forms are unchanged if $(\sqrt k,\delta)$ is replaced by $(-\sqrt k,-\delta)$, as they are bilinear in $(\boldsymbol\nu^\alpha,\bfE)$ and in $(\nu^\alpha_0,\beta_{t_0u})$. By \eqref{eq:PD-formula}, which also holds on $\overline U_{t_0u}$, the restriction of $\tilde a_\alpha-\tilde a_{\alpha'}$ to each fibre represents $\PD(c_{\alpha\alpha'})$. By Proposition~\ref{prop:PF}, $\vartheta\bfE=\sfM\bfE+\frac1{1-\lambda}(0,0,0,\dd\beta_{t_0u})^{\mathsf T}$, where $\dd\beta_{t_0u}$ is the exterior derivative along the fibres. By Proposition~\ref{prop:inhomogeneous}(a) and the definition of $\Lop$, $\vartheta\boldsymbol\nu^\alpha=\sfM\boldsymbol\nu^\alpha+\frac{\Lop\nu^\alpha_0}{1-\lambda}(0,0,0,1)^{\mathsf T}$. Using \eqref{eq:B-flat} and the fact that the last row and the last column of $\sfB$ are $(-(1-\lambda),0,0,0)$ and $(1-\lambda,0,0,0)^{\mathsf T}$, we obtain
\[
\vartheta\tilde a_\alpha=\frac{\Lop\nu^\alpha_0}{128}\,\eta-\frac{\nu^\alpha_0}{128}\,\dd\beta_{t_0u},
\qquad\text{hence}\qquad
\dd\tilde a_\alpha=\frac{\dd u}{u}\wedge\vartheta\tilde a_\alpha=\Theta+\dd\mu_\alpha ,
\]
with
\[
\Theta=\frac{\dd u}{u}\wedge\frac{\Lop\nu^\alpha_0}{128}\,\eta=\frac{\ii\sqrt7}{128\pi^2}\,r_0(u)\,\frac{\dd u}{u}\wedge\frac{\eta}{\delta}.
\]
The last expression, which follows from Proposition~\ref{prop:source}, shows that $\Theta$ is a holomorphic $4$-form on $\overline X_{B^\circ}$ that does not depend on $\alpha$.

\emph{Comparison.} The closed current $T=e_{\chi_0}[\overline S]+\Theta$ satisfies $T=\dd P_\alpha$ on $\mathrm{pr}^{-1}(W_\alpha)$, where $P_\alpha=\tilde a_\alpha-\mu_\alpha-[G^\alpha]$, by \eqref{eq:local-cycle} and the formula for $\dd\tilde a_\alpha$. On $\mathrm{pr}^{-1}(W_\alpha\cap W_{\alpha'})$ the difference $P_\alpha-P_{\alpha'}=(\tilde a_\alpha-\tilde a_{\alpha'})-(\mu_\alpha-\mu_{\alpha'})-[C_{\alpha\alpha'}]$ is closed; here $C_{\alpha\alpha'}$ is the closed $5$-chain swept out by the cycles $c_{\alpha\alpha'}$. Since $W_\alpha\cap W_{\alpha'}$ is contractible, the homology of $\mathrm{pr}^{-1}(W_\alpha\cap W_{\alpha'})$ in degree $3$ is spanned by cycles $\{u\}\times c'$, where $c'$ is a $3$-cycle in the fibre over $u$. On such a cycle the forms $\mu$ vanish, the integral of $\tilde a_\alpha-\tilde a_{\alpha'}$ is $c_{\alpha\alpha'}\cdot c'$, and so is that of $[C_{\alpha\alpha'}]$, because $C_{\alpha\alpha'}\cdot(\{u\}\times c')=c_{\alpha\alpha'}\cdot c'$ (the base directions come first in both orientations). Hence $P_\alpha-P_{\alpha'}$ is exact. Both $e_{\chi_0}[\overline S]$ and $\Theta$ are $\chi_0$-isotypic, and by \S\ref{subsec:classes} the $\chi_0$-part of $H^4(\overline X_{B^\circ},\C)$ is identified with $E_2^{1,3}$. As $T$ is exact on each $\mathrm{pr}^{-1}(W_\alpha)$, the image of $[T]$ in $E_2^{1,3}$ is, up to a universal sign, the \v{C}ech cocycle formed by the classes of the $P_\alpha-P_{\alpha'}$ (cf.~\cite{Zucker1976,CarlsonMullerStachPeters2017}), and this cocycle vanishes. Therefore $T$ is exact, that is, $e_{\chi_0}\PD(\overline S)=-[\Theta]$. Multiplying by $(2\pi\ii)^2=-4\pi^2$ and using the second expression for $\Theta$ gives the assertion.
\end{proof}

\subsection{The class of \texorpdfstring{$S$ on $X_B$}{S on X\_B}}\label{subsec:class-theorem}

For a class $\Xi\in H^4(X_B,\C)^{\chi_0}$ and $\zeta\in\{\pm1,\pm\ii\}$ let $\Xi_\zeta=\frac14\sum_{k=0}^3\zeta^{-k}(\rho^*)^k\Xi$ denote its $\zeta$-eigencomponent for $\rho^*$.

\begin{theorem}\label{thm:class}
Let $\Xi=e_{\chi_0}\PD(S)\in H^4(X_B,\C)^{\chi_0}$. Then $\Xi_{\ii}=\Xi_{-\ii}=0$ and
\[
(2\pi\ii)^2\,\Xi_{-1}=\frac{1}{56\sqrt{-7}}\,\bigl[P(\theta)\Omega_{t_0}\bigr]\qquad\text{in }H^4(X_B,\C).
\]
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:injective} it suffices to prove the identities after restriction to $X_{B^\circ}$, which commutes with $\rho^*$. Write $r_0(u)=\sum_mc_mu^m/(u^4-1)^2$ and let $f_\zeta$ be the sum of the terms with $\ii^m=\zeta$. As $(u^4-1)^2$ is invariant under $u\mapsto\ii u$, Proposition~\ref{prop:class-open} and \eqref{eq:rho-on-forms} show that on $X_{B^\circ}$ the class $(2\pi\ii)^2\Xi_\zeta$ is represented by $\frac{\dd u}{u}\wedge\frac{\ii\sqrt7}{32\delta}f_\zeta\,\eta$. Since $r_0$ is even, $f_{\pm\ii}=0$. The numerator of $r_0$ is $4(3u^{12}-105u^{10}-1614u^8-7574u^6-2709u^4-2401u^2)$; keeping the terms with $m\equiv2\pmod4$ gives
\[
f_{-1}=\frac{4(-105u^{10}-7574u^6-2401u^2)}{343(u^4-1)^2}=-\frac4{49}\,\frac{u^2(343+1082u^4+15u^8)}{(1-u^4)^2}=-\frac4{49}\,b_P .
\]
Comparing with Lemma~\ref{lem:reduction}(b), we see that $(2\pi\ii)^2\Xi_{-1}$ is represented by $-\frac{4}{49}\cdot\frac{\ii\sqrt7}{32}=-\frac{\ii\sqrt7}{392}=\frac{1}{56\sqrt{-7}}$ times $P(\theta)\Omega_{t_0}$.
\end{proof}

\section{Proof of Theorem~\texorpdfstring{\ref{thm:main}}{1.1}}\label{sec:proof}

By Lemma~\ref{lem:gamma}(b) the series in Theorem~\ref{thm:main} equals $\frac{1}{\pi(2\pi\ii)^3}\int_\gamma P(\theta)\Omega_{t_0}$, and $\gamma$ is a compact cycle in $X_B$. Let $\Xi$ be as in Theorem~\ref{thm:class}. Since $e_{\chi_0}\gamma=\gamma$ by Lemma~\ref{lem:gamma}(c), Proposition~\ref{prop:intersection} gives $\int_\gamma\Xi=\int_{e_{\chi_0}\gamma}\PD(S)=\int_\gamma\PD(S)=S\cdot\gamma=2$. By Theorem~\ref{thm:class}, $\Xi=\Xi_1+\Xi_{-1}$. As $\Xi_1$ is $\rho$-invariant, we have $\int_\gamma\Xi_1=\frac14\int_{\gamma+\rho_*\gamma+\rho^2_*\gamma+\rho^3_*\gamma}\Xi_1$, which vanishes by Lemma~\ref{lem:gamma}(c).
Hence $\int_\gamma\Xi_{-1}=2$, and Theorem~\ref{thm:class} yields
\[
\int_\gamma P(\theta)\Omega_{t_0}=56\sqrt{-7}\,(2\pi\ii)^2\int_\gamma\Xi_{-1}=112\,\ii\sqrt7\,(2\pi\ii)^2=-448\,\ii\sqrt7\,\pi^2 .
\]
Since $\pi(2\pi\ii)^3=-8\ii\pi^4$, the series equals $\frac{-448\ii\sqrt7\,\pi^2}{-8\ii\pi^4}=\frac{56\sqrt7}{\pi^2}$. \qed

\backmatter

\bmhead{Supplementary information}
The file \texttt{verify\_computations.py} performs the computer calculation described in Appendix~\ref{app:computation}. It requires Python~3 with SymPy ($\ge1.12$) and mpmath.

\section*{Declarations}

\begin{itemize}
\item \textbf{Competing interests.} The authors declare no competing interests.
\item \textbf{Code availability.} The script verifying the computation in Appendix~\ref{app:computation} is provided as supplementary material.
\item \textbf{Use of AI tools.} Claude Opus~5.5 (Anthropic) was  used to revise the draft, including language editing, the correction of errors and the rewriting of several proofs, and to write the script \texttt{verify\_computations.py}. The authors take full responsibility for the content of this article.
\end{itemize}

\begin{appendices}

\section{The computer calculation}\label{app:computation}

We explain how the identity \eqref{eq:residue-identity} reduces to finite polynomial arithmetic in the function field $K=\Q(L)[h]/(h^2-L(2L^2-3L+2))$, and how it was verified.

\emph{The parameter $w$.} Put $w=\ii u=-h/L$. Replacing the coordinate $u'$ on $E$ by $w'=\ii u'$ multiplies both $b$ and $\Delta$ in \S\ref{subsec:residue} by the same constant, so the functions $j_0,j_1,j_2$ of \eqref{eq:j-coefficients} are unchanged if $\partial_{u'}$ is replaced by $\partial_{w'}$. With this choice all data are defined over $\Q$. On $K$ the derivation $\partial=\dd/\dd w$ is determined by $\dd L/\dd w=-Lh/(L^2-1)$, which follows from $\dd u/\dd L=\ii(L^2-1)/(Lh)$.

\emph{Homogeneity.} Let $\hat q_i=\frac{u'}{28}x_i(e',r)=\frac{w'}{28}\,c_i\,\ell_i^8/P_0^2$ with $(c_1,c_2,c_3,c_4)=(-A/L^2,\,-L^2A,\,L^2/A,\,1/(L^2A))$ and $\ell=(r,1,r+1,r+L)$. At fixed $s$ we have $q_i=sx_i=(w/w')\,\hat q_i$. Let $N_i^{(d)}$ ($d=1,2,3$) be the homogeneous part of degree $d$ of $N_i$ as a polynomial in $q$. Then $b=\sum_d(w/w')^db^{(d)}$ and $\Delta=(w/w')\Delta_1$, where $b^{(d)}=\frac18\bigl(N^{(d)}_1(\hat q)m_1-N^{(d)}_2(\hat q)m_2+N^{(d)}_3(\hat q)m_3\bigr)$ and $\Delta_1=\partial_{w'}\bigl(\sum_i\hat q_i\bigr)-\frac1{w'}\sum_i\hat q_i$ do not involve $s$. Put $J_d=-2b^{(d)}/\Delta_1$ and $\alpha=-1/w$. At fixed $s$ we have $-2b/\Delta=\sum_d(w/w')^{d-1}J_d$; differentiating with respect to $w'$ and evaluating at $w'=w$ gives
\begin{gather*}
j_0=\sum_dJ_d,\qquad j_1=-\frac{J^{[1]}}{\Delta_1},\qquad j_2=\frac{J^{[2]}\Delta_1-J^{[1]}(\partial\Delta_1+\alpha\Delta_1)}{2\Delta_1^3},\\
J^{[1]}=\sum_d\bigl(\partial+(d-1)\alpha\bigr)J_d,\\
J^{[2]}=\sum_d\bigl(\partial^2+2(d-1)\alpha\partial+(d-1)\partial\alpha+(d-1)^2\alpha^2\bigr)J_d ,
\end{gather*}
where $\partial$ acts on coefficients, at fixed $r$.

\emph{Polynomial form.} The logarithmic derivatives are $\partial_r\log x_i=\mathsf e_i/P_0$ and $\partial_{w'}\log x_i=\mathsf f_i/(r+L)$ with
\begin{gather*}
\mathsf e_1=6L+4(L+1)r+2r^2,\qquad \mathsf e_2=-2L-4(L+1)r-6r^2,\\
\mathsf e_3=-2L+(4L-4)r+2r^2,\qquad \mathsf e_4=-2L+(4-4L)r+2r^2,\\
\mathsf f_i=\frac{\partial c_i}{c_i}(r+L)-2\,\partial L+8\,\delta_{i4}\,\partial L .
\end{gather*}
Hence the minors are $m_i=\mathsf m_i/(P_0(r+L))$ with polynomials $\mathsf m_1=\mathsf e_2\mathsf f_3-\mathsf f_2\mathsf e_3$, $\mathsf m_2=\mathsf e_1\mathsf f_3-\mathsf f_1\mathsf e_3$, $\mathsf m_3=\mathsf e_1\mathsf f_2-\mathsf f_1\mathsf e_2$ of degree $3$. Also $\Delta_1=\mathcal D/P_0^3$ with a polynomial $\mathcal D$ of degree $11$, and $J_d=-\mathcal N_d/(4P_0^{2d-2}(r+L)\mathcal D)$, where $\mathcal N_d=\sum_{i=1}^3(-1)^{i+1}N^{(d)}_i(P_0^2\hat q)\,\mathsf m_i$ is a polynomial of degree $8d+3$.

\emph{Residues.} Let $Q_{\rm m}=L^2Q$, which is monic of degree $4$ in $r$. For $\mathsf G\in K[r]$ of degree less than $4n$,
\[
\sum_{Q_{\rm m}(r_*)=0}\Res_{r=r_*}\frac{\mathsf G(r)}{Q_{\rm m}(r)^n}\,\dd r=[r^{4n-1}]\,\mathsf G,
\]
the coefficient of $r^{4n-1}$, because the left-hand side is minus the residue at $\infty$. Since $k^{-1/2}\varphi_e^{-m}=k^{(m-1)/2}L^{2m}P_0^m/Q_{\rm m}^m$ for odd $m$, we get $\mathcal R=L^{10}[r^{19}]\mathsf G_5+L^{6}[r^{11}]\mathsf G_3+L^2[r^3]\mathsf G_1$, where $\mathsf G_5$, $\mathsf G_3$ and $\mathsf G_1$ are the remainders of $-\frac25k^2P_0^5j_0$, $-\frac4{15}kP_0^3j_1$ and $-\frac{16}{15}P_0j_2$ modulo $Q_{\rm m}^5$, $Q_{\rm m}^3$ and $Q_{\rm m}$. Here the denominators $P_0$, $r+L$ and $\mathcal D$ are inverted modulo powers of $Q_{\rm m}$. This is possible because the roots of $Q$ are not punctures and $\mathcal D\equiv\alpha P_0^3$ modulo $Q_{\rm m}$; the latter holds because $\Delta_1=\partial_{w'}(s\Phi)=-1/w$ at $w'=w$ and $r=r_p$, by the computation in \S\ref{subsec:Sigma}. The coefficients of $Q_{\rm m}$ depend on $w$, so reduction modulo $Q_{\rm m}^n$ does not commute with $\partial$. All derivatives are therefore taken before reducing: it suffices to know $J_d$ modulo $Q_{\rm m}^5$, $\partial J_d$ modulo $Q_{\rm m}^3$ and $\partial^2J_d$ modulo $Q_{\rm m}$.

Carrying out these operations in exact arithmetic in $K$ gives \eqref{eq:residue-identity}. We implemented the computation with SymPy, representing elements of $K$ as pairs of rational functions of $L$ and inverting modulo powers of $Q_{\rm m}$ by the extended Euclidean algorithm and Newton iteration; it takes about half an hour on a laptop. The supplementary script \texttt{verify\_computations.py} also contains an independent numerical check. It evaluates the residues in Proposition~\ref{prop:residue-formula} directly, by numerical contour integration around the roots of $Q$ with $60$-digit precision, at both points of $E$ over each of three sample values of $u$; here the parameter $u$ is used, and the derivatives with respect to $u'$ are computed from power series in $u'-u$. The results agree with \eqref{eq:residue-identity} to about $40$ significant digits. The script also re-checks several identities that are proved by hand in the paper (Proposition~\ref{prop:PF}, Lemma~\ref{lem:key}, \eqref{eq:B-flat} and the formulas for $b_P$ and $f_{-1}$) and evaluates the series to $45$ digits; the option \texttt{--quick} omits the exact computation.

\end{appendices}

\bibliography{guillera_pi2_proof}

\end{document}